\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Harper's theorem at every rank for root lattices},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.1, December 29, 2026},
  pdfkeywords={root lattices, Hermitian vector bundles, Arakelov degree, tensor products, edge-isoperimetric inequality, distributive lattices}
}
\usepackage[nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\hdeg}{\widehat{\deg}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Gr}{\operatorname{gr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ebar}{\overline{E}}
\newcommand{\Fbar}{\overline{F}}

\newcommand{\Prob}{\mathbb{E}}

\title[Harper's theorem at every rank for root lattices]{Harper's theorem at every rank\\ for root lattices}
\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}

\begin{document}

\begin{abstract}
For $d\ge2$ let $E_d$ be the root lattice $A_d$, scaled to covolume one and
viewed as a Hermitian vector bundle over $\operatorname{Spec}\Z$.  For every word in
the lattices $E_d$ and their duals, and for every dimension $r$, we determine the
least value of $-\hdeg W$ over the $r$-dimensional subspaces $W$ of the tensor
product defined over $\Qbar$.  It is the minimum, over the down-sets $D$ of size $r$ of a product of chains, of
the sum over all lines $\ell$ of a price of $|D\cap\ell|$ that depends on the
direction of $\ell$: for a letter $E_d$ it is
$p_t=\tfrac12\bigl(\log(t+1)-\tfrac td\log(d+1)\bigr)$, and for a dual letter
$E_d^\vee$ it is $p_{d-t}$.  It is attained over $\Q$.  For $d=2$ this is Harper's edge-isoperimetric theorem for the cube,
in the form obtained earlier for the hexagonal lattice; the value for words in $E_3$ and its dual was obtained in the same earlier work.  For words in the
lattices $E_d$ themselves we prove that every minimizer is defined over $\Q$,
is the intersection of the zero-sum subspace with the span of its own coordinate
support, and is spanned by products of root differences.  For the tensor powers $E_d^{\otimes n}$, every minimizer of a given dimension is the span of a down-set in a product of flags of root-difference bases exactly when a finite combinatorial condition on
minimum-cost subsets of a grid holds at that dimension (no two incomparable
slices).  We verify the condition for $d=2$ and every number of factors (using the edge-isoperimetric theorem of the cube), for $n\le2$ and every $d$, and, for $E_3^{\otimes3}$, $E_4^{\otimes3}$ and
$E_3^{\otimes4}$, by exact computer-assisted enumeration.
\end{abstract}

\maketitle

\begin{center}
\small Version 2.1, December 29, 2026
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{The theorem of Harper}
For a subset $S$ of the cube $\{0,1\}^n$ let $\partial S$ be the set of edges
of the cube with exactly one endpoint in $S$.  Harper~\cite{Harper},
Lindsey~\cite{Lindsey}, Bernstein~\cite{Bernstein} and Hart~\cite{Hart} proved that for
every $n$ and $r$ the first $r$ vertices of the binary order minimize $|\partial S|$
among the $r$-element subsets, and that these initial segments are nested.  For a statement see~\cite[\S1]{Ellis}.  The
subsets that minimize can be organized as down-sets, and the edge boundary is a
sum over the lines of the cube of a concave function of the number of points of $S$ on
the line.  The same structure, with the cube replaced by a product of chains and the
concave function by a price depending on the direction, is the subject of the local--global
principle of Ahlswede and Cai~\cite{AhlswedeCai}, and of a large literature on
isoperimetric problems in products of graphs; see Bezrukov~\cite{Bezrukov}, Bezrukov, Kuzmanovski and Lim~\cite{BezrukovKuzmanovskiLim}, and Kuzmanovski~\cite{Kuzmanovski}.

In an earlier paper~\cite{BakerHL} we showed that this combinatorial theorem has an
arithmetic form.  Let $E$ be the hexagonal lattice of covolume one, viewed as a
Hermitian vector bundle over $\operatorname{Spec}\Z$, and write
$\Delta(W)=-\hdeg W$, where $\hdeg$ is the Arakelov degree.  For $0\le r\le 2^n$ the least value of $\Delta(W)$ over the
$r$-dimensional subspaces $W$ of $E^{\otimes n}$ defined over $\Qbar$ is
$\tfrac14\log\tfrac43$ times the least edge boundary of an $r$-element
subset of the cube $\{0,1\}^n$.  The lattice $E$ is the root lattice $A_2$.  In
this paper we replace $A_2$ by $A_d$, $d\ge2$, and allow words in which the
letters $A_d$, their duals, and different values of $d$ are mixed.

\subsection{The value theorem}
Let $d\ge2$ and let $E_d$ be the sublattice $\{x\in\Z^{d+1}:\sum x_i=0\}$ with the
inner product $\|x\|^2=(d+1)^{-1/d}\sum_i x_i^2$; its covolume is one.  Put
\begin{equation}
  p^{(d)}_t=\frac12\Bigl(\log(t+1)-\frac td\log(d+1)\Bigr),\qquad 0\le t\le d.
  \label{eq:price}
\end{equation}
Then $p^{(d)}_0=p^{(d)}_d=0$, the sequence is strictly concave, and
$p^{(d)}_t$ is the logarithm of the covolume of the sublattice of $E_d$ spanned by the root differences
$e_i-e_j$ with $i,j$ in a fixed set of $t+1$ coordinates
(\Cref{lem:support}).  For $d=2$ one gets $p_1^{(2)}=\tfrac14\log\tfrac43$, the constant of~\cite{BakerHL}.

A \emph{word} is a sequence of letters $\Ebar_1,\dots,\Ebar_n$, each of which is one of
the lattices $E_{d_j}$ (a \emph{primal} letter) or its dual $E_{d_j}^\vee$ (a \emph{dual} letter).  Let
$\Pi=\prod_{j=1}^n\{1,\dots,d_j\}$; its elements are ordered coordinatewise, and
a \emph{down-set} is a subset $D\subset\Pi$ with $u\in D$, $u'\le u\Rightarrow u'\in D$.  A
\emph{line in the direction} $j$ is a subset of $\Pi$ on which all coordinates except the $j$-th are constant.
Put $q^{(j)}_t=p^{(d_j)}_t$ if $\Ebar_j$ is primal and $q^{(j)}_t=p^{(d_j)}_{d_j-t}$ if it is dual, and for $T\subset\Pi$
\begin{equation}
  B(T)=\sum_{j=1}^n\ \sum_{\ell\ \text{in direction }j}q^{(j)}_{|T\cap\ell|},\qquad
  \beta(r)=\min\{B(T):T\subset\Pi,\ |T|=r\}.
  \label{eq:B}
\end{equation}
For $d_j=2$ and $n$ equal letters, $B(T)=\tfrac14\log\tfrac43\,|\partial T|$, with $\partial T$ the edge boundary
in $\{1,2\}^n$.  For a number field $K$, a Hermitian vector bundle $\Fbar$ over $\operatorname{Spec}\OK$ and a $K$-subspace $W\subset F$, we
write $\Delta(W)=-\hdeg W$ for the negative of the Arakelov degree of $W$ with the induced structure
(\Cref{sec:prelim}); when $K=\Q$ and $F\subset\R^N$ is a lattice, $\Delta(W)$ is the logarithm of the covolume of
$W\cap F$ in $W\otimes\R$.

\begin{theoremA}[\Cref{thm:value}]
Let $\Ebar_1,\dots,\Ebar_n$ be a word, $N=\prod d_j$ and $0\le r\le N$.  The least value of
$\Delta(W)$ over all $r$-dimensional subspaces $W$ of $E_1\otimes\cdots\otimes E_n$ defined over $\Qbar$ is
$\beta(r)$.  It is also the minimum of $B(D)$ over the down-sets $D\subset\Pi$ with $|D|=r$, and it
is attained over $\Q$, by the span of a down-set in suitable product bases.
\end{theoremA}

For words whose letters all have rank two, Theorem~A is \cite[Theorem~3.12]{BakerHL} (each of $E_2$ and $E_2^\vee$ is a hexagonal lattice of covolume one), and for the words $E_3^{\otimes n}$ and $(E_3^\vee)^{\otimes n}$ its value, as a minimum over down-sets, is \cite[Theorem~9.13(a)]{BakerHL}; for every word whose letters are $E_3$ and $E_3^\vee$ it follows from \cite[Theorem~9.3(b)]{BakerHL} with \cite[Corollary~9.12 and Lemmas~9.4 and~9.5(a)]{BakerHL}, in the form of a minimum over down-sets.

For $n$ equal primal letters $E_d$, the minimum of $B$ is the minimum over
subsets of the grid $\{1,\dots,d\}^n$ of the sum over all $nd^{n-1}$ lines of $p_{|T\cap\ell|}$.  More generally, the lower bound holds for subspaces defined over any number field $K$, with the structure of $E_1\otimes\cdots\otimes E_n$ over $\mathcal O_K$ (\Cref{thm:compare}), by an induction on $n$ whose
step is an inequality for a single tensor factor (\Cref{prop:onestep}); the equality analysis
below is a study of the cases of equality in that inequality.

\subsection{Minimizers}
Let $H_d\subset\Q^{d+1}$ be the zero-sum subspace, so that $E_d\otimes\Q=H_d$.  For a word of primal letters $E_{d_1},\dots,E_{d_n}$
put $H=H_{d_1}\otimes\cdots\otimes H_{d_n}\subset\Q^{\prod(d_j+1)}$, a subspace of the space of functions on the set of
products of coordinates.  For a subspace $W\subset H\otimes K$, its \emph{support} $S$ is the set of coordinates on which some
element of $W$ does not vanish, and $K^S$ is the space of vectors supported in $S$.  A \emph{root difference} is a vector $e_a-e_b$
of $\Z^{d+1}$ with $a\ne b$.

\begin{theoremB}[\Cref{thm:shape}]
Let $\Ebar_1,\dots,\Ebar_n$ be primal letters $E_{d_1},\dots,E_{d_n}$, let $K$ be a number field, and let $W\subset E_1\otimes\cdots\otimes E_n\otimes K$ be
an $r$-dimensional subspace with $\Delta(W)=\beta(r)$.  Then
\begin{enumerate}[label=\textup{(\roman*)}]
\item $W=(H\otimes K)\cap K^S$, where $S$ is the support of $W$; in particular $W$ is defined over $\Q$;
\item $W$ is spanned by tensor products $(e_{a_1}-e_{b_1})\otimes\cdots\otimes(e_{a_n}-e_{b_n})$ of root differences;
\item for every $j$, writing the word as $\Ebar_j\otimes\Fbar$, $W=\bigoplus_{T}A_T\otimes F_T$, where $T$ runs over subsets of
$\{1,\dots,d_j+1\}$ with at least two elements, $A_T$ is the space of zero-sum vectors supported on $T$, and the $F_T\subset F$ are independent subspaces.
\end{enumerate}
\end{theoremB}

For the word $E_2^{\otimes n}$, the rationality in (i) and the statement (ii) are in substance the equality clause of \cite[Theorem~3.6]{BakerHL}; for a first letter $E_3$, a decomposition of the form (iii), modulo $E_3\otimes K_W$ where $K_W=\{y\in F:E_3\otimes y\subset W\}$, appears in \cite[Theorem~9.7]{BakerHL} as a necessary condition for the vanishing of its error term $\mathcal M(W)$, hence for equality in its inequality without that term.

\subsection{Product flags}
For orderings $\sigma_1,\dots,\sigma_n$ of the coordinate sets, let $f^{(j)}_t=e_{\sigma_j(t+1)}-e_{\sigma_j(1)}$ for $1\le t\le d_j$; these form
a basis of $E_{d_j}$ adapted to the flag of the subspaces $A_{\{\sigma_j(1),\dots,\sigma_j(t+1)\}}$.  For a down-set $D\subset\Pi$ let
$W_D$ be the span of the products $f_u=f^{(1)}_{u_1}\otimes\cdots\otimes f^{(n)}_{u_n}$ with $u\in D$.  We call such $W_D$ a \emph{product-flag
down-set span}.  By \Cref{lem:flagprice}, $\Delta(W_D)=B(D)$.  A subset $T\subset\Pi$ \emph{has a clash in the direction $j$} if two of
its slices $T_k=\{z:(z_1,\dots,z_{j-1},k,z_{j+1},\dots,z_n)\in T\}$, $1\le k\le d_j$, are incomparable under inclusion.

\begin{theoremC}[\Cref{thm:flags}, \Cref{thm:clashfree}]
Let $d\ge2$, $n\ge1$, $0\le r\le d^n$, and consider the word $E_d^{\otimes n}$.  Call $(d,n,r)$ \emph{clash-free} if no subset $T\subset\{1,\dots,d\}^n$
with $|T|=r$ and $B(T)=\beta(r)$ has a clash in any direction.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $(d,n,r)$ is clash-free, then every $r$-dimensional subspace $W$ of $E_d^{\otimes n}\otimes\Qbar$ with $\Delta(W)=\beta(r)$ is a product-flag down-set
span $W_D$, with $D$ a down-set with $|D|=r$ and $B(D)=\beta(r)$.  If $(d,n,r)$ is not clash-free, then there is a subspace $W$ with $\Delta(W)=\beta(r)$ that is not a product-flag down-set span.
\item $(d,n,r)$ is clash-free for all $r$ in each of the following cases: $d=2$ and $n\ge1$ arbitrary; $n\le2$ and $d\ge2$ arbitrary; $(d,n)=(3,3)$, $(4,3)$ or $(3,4)$.
\end{enumerate}
The last three cases are computer-assisted: they rest on an exhaustive enumeration with exact integer arithmetic, carried out by two different methods (\Cref{sec:clash}).
\end{theoremC}
Of the two methods, the first is exact and exhaustive and carries the proof; the second, whose search runs in floating point before an exact final comparison, is a cross-check (see the proof of \Cref{thm:clashfree}(c)).  For $d=2$, (a) and (b) together are equivalent to the equality clause of \cite[Theorem~3.6]{BakerHL}.  For $d=3$ and $n\in\{2,3\}$, \cite[Theorem~9.13(b)]{BakerHL} shows moreover that no $3$-dimensional minimizer of $E_3^{\otimes n}$ lies in a $4$-dimensional one; (a) describes the minimizers of each dimension separately.

The combinatorial reductions behind \Cref{thm:clashfree} (\Cref{sec:clash}) hold for every strictly concave price sequence in place of $p^{(d)}$.

\subsection{Methods and related work}
The inequality for one tensor factor (\Cref{prop:onestep}) compares the degree of $W\subset E_d\otimes F$ with the degrees of the
$d+1$ coordinate images $x_iW\subset F$, taken in a random order and
reduced modulo the images of the preceding coordinates.  The comparison uses the quotient $Q$ of the direct sum of the images by $W$, a
density filtration of $Q$ in the sense of Harder--Narasimhan, a determinant inequality for a coisometric frame, and a majorization argument for the ranks.
The equality analysis rests on a lemma on families of subspaces with vanishing loss (\Cref{lem:D}): such a family has a basis adapted to every member
(and every one of its basis vectors lies in a fixed number of members).  The adapted basis is the content of the common-basis theorem for distributive
lattices of subspaces, due to Gr\"atzer~\cite{Gratzer} and Klyachko~\cite[\S2.2.2]{Klyachko} (the latter cited here from~\cite{JafariKaveh}); a matroid analogue, with the valuation clause that rank must satisfy,
is Proposition~4.4 of Jafari and Kaveh~\cite{JafariKaveh}; and the Koszul criterion of Backelin~\cite{Backelin} and of Polishchuk and Positselski~\cite{PP} identifies
distributivity of the lattices generated by the subspaces $V^{\otimes i}\otimes R\otimes V^{\otimes(n-i-2)}$ with Koszulness.  We do not use the common-basis theorem; the proof of \Cref{lem:D} is
direct, by peeling off a minimal nonzero subspace on which the loss vanishes.

Each $E_d$ and each $E_d^\vee$ is semistable of slope zero (by \Cref{thm:value} for a word of one letter, $\Delta(W)\ge q^{(1)}_{\dim W}\ge0$), so the tensor product is semistable
(see \cite[\S1.1 and Theorem~2.8]{BakerHL} for this background), which gives
$\Delta(W)\ge0$; \Cref{thm:value} replaces $0$ by the least value $\beta(r)$
in each dimension.

Products of codes give an analogue: the generalized Hamming weights of a product of codes were studied by Wei and Yang~\cite{WeiYang} and
Schaathun~\cite{Schaathun}.  The combinatorial local--global principles of Ahlswede and Cai~\cite{AhlswedeCai},
of Bezrukov, Kuzmanovski and Lim~\cite{BezrukovKuzmanovskiLim} and of
Kuzmanovski~\cite{Kuzmanovski} concern the nestedness of optimal sets in products of graphs;
for the grid graphs, that is, products of paths, whose edge boundary differs from the line costs used here, see also Bollob\'as and Leader~\cite{BollobasLeader} and
Ahlswede and Bezrukov~\cite{AhlswedeBezrukov}.  For words whose letters all have rank two the value theorem is \cite[Theorem~3.12]{BakerHL}; for the words $E_3^{\otimes n}$ and $(E_3^\vee)^{\otimes n}$ it is \cite[Theorem~9.13(a)]{BakerHL}, and for every word in $E_3$ and $E_3^\vee$ it follows from \cite[Theorem~9.3(b), Corollary~9.12 and Lemmas~9.4 and~9.5(a)]{BakerHL}.  For $r=1$ over $\Q$, the value of Theorem~A for words whose letters have rank at most~$42$ follows from Kitaoka's theorem that positive definite $\Z$-lattices of rank at most~$42$ are of $E$-type \cite[Theorem~1 and Lemma~2]{Kitaoka77}.  Beyond this $r=1$ case over $\Q$, we have not found in the literature the value theorem for words with a letter of rank at least four or for words that mix letters of different ranks, the form $(H\otimes K)\cap K^S$ of the minimizers and, for $d\ge3$, their rationality and their generation by products of root differences (\Cref{thm:shape}), the criterion of \Cref{thm:flags} for $d\ge3$, the case $d\ge4$ of \Cref{thm:clashfree}(a), or the cases $(3,3)$, $(4,3)$ and $(3,4)$ of \Cref{thm:clashfree}(c).

\subsection{Organization}
\Cref{sec:prelim} collects the preliminaries on Hermitian lattices and root lattices.  \Cref{sec:comb} gives the combinatorial lemmas on line prices.
\Cref{sec:onestep} proves the inequality for one tensor factor, \Cref{sec:value} deduces \Cref{thm:value}, \Cref{sec:equality} proves \Cref{thm:shape}, and
\Cref{sec:flags} treats product flags and clashes.

\subsection*{Version 2}
Version 2 corrects the abstract: the description of the price for dual letters is corrected (Version~1 gave the price
of a primal letter for every letter), and the description of the results on product flags is restricted to the tensor
powers $E_d^{\otimes n}$, as in Theorem~C.  It writes out the proof of \Cref{lem:basic}(c), including the fact that the
degree of a dual bundle is minus the degree, and the proof of Karamata's inequality in \Cref{lem:karamata}(a).  It
completes the proof of the equality clause of \Cref{lem:karamata}(b) and of the fact, used in \Cref{sec:flags}, that the
rows of a $0/1$ matrix form a chain exactly when its columns do, and it derives the endpoint $a/b=2$ of \Cref{rem:sharp}
from the endpoint $a/b=\tfrac12$ by complementation.  The proofs of \Cref{lem:relspace}(c) and \Cref{lem:entropy} each gain
one clarifying sentence.  It credits the earlier paper~\cite{BakerHL} at each result it anticipates: the value theorem for
words whose letters all have rank two \cite[Theorem~3.12]{BakerHL} and for the words $E_3^{\otimes n}$ and
$(E_3^\vee)^{\otimes n}$ \cite[Theorem~9.13(a)]{BakerHL} (and, for every word in $E_3$ and $E_3^\vee$, \cite[Theorem~9.3(b)]{BakerHL}), the rationality in Theorem~B(i) and Theorem~B(ii) for $E_2^{\otimes n}$, and the case $d=2$ of Theorem~C and of \Cref{thm:clashfree}(b) \cite[Theorem~3.6]{BakerHL}, a necessary condition of the form of Theorem~B(iii) for one letter $E_3$
\cite[Theorem~9.7]{BakerHL}, and the non-nesting of minimizers of dimensions $3$ and $4$ for $E_3^{\otimes2}$ and
$E_3^{\otimes3}$ \cite[Theorem~9.13(b)]{BakerHL}; and it says which cases it has not found in the literature.  It attributes
\Cref{lem:compress} to Ahlswede and Cai, it cites Bezrukov, Kuzmanovski and Lim, and it compares \Cref{thm:value} with the
semistability of tensor products.  It gives exact references for several of the results cited, among them the
edge-isoperimetric theorem of the cube and MacMahon's formula, and it describes the second method in the proof of
\Cref{thm:clashfree}(c) as a cross-check of the first.  In the remark after \Cref{thm:value}, ``the covolume'' now reads
``the logarithm of the covolume'', and in \Cref{rem:sharp} it corrects the description of the breakpoints.  The programs
behind \Cref{thm:clashfree}(c) and \Cref{rem:evidence,rem:sharp} are deposited with this version as ancillary files.  No
theorem has changed: every theorem, proposition, lemma, corollary and definition of Version~1 is stated as before, with the
same numbering.

\subsection*{Version 2.1}
Version~2.1 (December~29, 2026; succeeding Version~2, doi:10.5281/zenodo.25553733) credits Kitaoka \cite[Theorem~1 and Lemma~2]{Kitaoka77} in Section~\ref{sec:intro} for the $r=1$ case of Theorem~A over $\Q$ for words of lattices of rank at most~$42$.  No statement or proof changes.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Hermitian bundles and degrees}
Throughout, $K$ is a number field with ring of integers $\OK$, $M_K$ is its set of places and, for $v\in M_K$, $n_v=[K_v:\Q_v]/[K:\Q]$, so that
$\sum_{v\mid\infty}n_v=1$.  A \emph{Hermitian vector bundle} $\Ebar$ over $\operatorname{Spec}\OK$ consists of a finite-dimensional $K$-vector space
$E$, an $\OK$-lattice $L_E\subset E$ and, at each archimedean place $v$, an inner product on $E_v=E\otimes_KK_v$ (Hermitian at a complex place).
Subspaces $U\subset E$ carry the induced structure (lattice $L_E\cap U$, restricted inner products) and quotients $E/U$ carry the quotient structure
(image of $L_E$, inner product of the orthogonal complement of $U_v$).  Tensor products and duals are formed in the usual way.  For a nonzero subspace $U$ with
basis $u_1,\dots,u_r$ the \emph{degree} is
\[
  \hdeg U=-\sum_{v\in M_K}n_v\log\|u_1\wedge\cdots\wedge u_r\|_v ,
\]
where $\Lambda^rE$ has the lattice $\Lambda^rL_E$ and the induced inner products, and $\|\cdot\|_v$ is the lattice norm at a finite place; it does not depend on the basis by the
product formula.  We put $\hdeg0=0$ and $\Delta(U)=-\hdeg U$.  For $K=\Q$ and a lattice $L\subset\R^N$ with the standard inner product, $\Delta(U)=\log\operatorname{covol}(L\cap U)$.
If $K'/K$ is a finite extension, base change leaves $\Delta(U)$ unchanged for subspaces $U$ defined over $K$ \cite[\S2.1]{BakerHL}; so $\Delta$ is defined for subspaces of $E\otimes\Qbar$
defined over a finite extension of $K$.  These conventions are those of~\cite{BakerHL}; see also Bost~\cite[Appendix~A]{BostBourbaki}. In the following lemma, (a) and (b) are \cite[\S2.1 and Lemma~2.2]{BakerHL} and (d) is contained in \cite[Lemma~2.4]{BakerHL}; we indicate the proofs, and we include the proof of (c) (the identity of (c) is also used in the proof of \cite[Lemma~9.4]{BakerHL}).

\begin{lemma}\label{lem:basic}
Let $\Ebar$ be a Hermitian vector bundle over $\operatorname{Spec}\OK$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $U\subset V\subset E$ then $\Delta(V)=\Delta(U)+\Delta(V/U)$, with the quotient structure on $V/U$.  For $A\subset B\subset C\subset E$ the quotient structure of $\overline B$ on $B/A$ coincides with the structure induced on $B/A\subset C/A$ by the quotient structure of $\overline C$.
\item Let $\varphi\colon A\to B$ be an isomorphism of Hermitian vector bundles (as $K$-spaces) and, for a basis $(a_i)$ of $A$, $|\det\varphi|_v=\|\wedge\varphi(a_i)\|_v/\|\wedge a_i\|_v$.
Then $\Delta(B)=\Delta(A)+\sum_vn_v\log|\det\varphi|_v$.  At a finite place $v$, $|\det\varphi|_v\le1$ if $\varphi(L_{A,v})\subset L_{B,v}$.
\item If $U\subset E$ and $U^\perp\subset E^\vee$ is its annihilator, with the structure induced from $\Ebar^\vee$, then $\Delta(U^\perp)=\Delta(U)-\Delta(\Ebar)$.
\item $\Delta(\Ebar\otimes\Fbar)=\rk F\cdot\Delta(\Ebar)+\rk E\cdot\Delta(\Fbar)$, and permuting the factors of a tensor product is an isometry.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b) follow by choosing a basis adapted to the flag, resp.\ from the definition; for a finite place, $\varphi(L_{A,v})\subset L_{B,v}$ means that
the matrix of $\varphi$ in lattice bases has entries in $\mathcal O_{K_v}$, so its determinant has absolute value at most one.

For (c), recall that $\Ebar^\vee$ has the lattice $L_{E^\vee}=\operatorname{Hom}_{\OK}(L_E,\OK)$
and, at each archimedean place $v$, the dual inner product on $E_v^\vee$, for which the dual basis
of an orthonormal basis of $E_v$ is orthonormal; by the Cauchy--Schwarz inequality the dual norm of
a linear form is its operator norm.

\emph{The degree of a dual.}  We show $\hdeg\Ebar^\vee=-\hdeg\Ebar$; we may assume $N=\dim E>0$.
Let $a_1,\dots,a_N$ be a basis of $E$ and $a^*_1,\dots,a^*_N$ the dual basis of $E^\vee$.  At a
place $v$ choose a basis $o_1,\dots,o_N$ of $E_v$ as follows: at an archimedean place an orthonormal
basis; at a finite place an $\mathcal O_{K_v}$-basis of $L_{E,v}$.  In both cases
$\|o_1\wedge\cdots\wedge o_N\|_v=1$ and the dual basis $o^*$ has
$\|o^*_1\wedge\cdots\wedge o^*_N\|_v=1$: at an archimedean place because $o^*$ is orthonormal; at a
finite place because $L_E$ is finitely generated and projective, so that
$L_{E^\vee,v}=\operatorname{Hom}_{\mathcal O_{K_v}}(L_{E,v},\mathcal O_{K_v})$ has the basis $o^*$,
and the top exterior powers of $L_{E,v}$ and $L_{E^\vee,v}$ are generated by
$o_1\wedge\cdots\wedge o_N$ and $o^*_1\wedge\cdots\wedge o^*_N$.  Write $a_i=\sum_j\alpha_{ji}o_j$ and $P=(\alpha_{ji})$.  Then $a^*_k=\sum_l\beta_{lk}o^*_l$ with $(\beta_{lk})=(P^{-1})^{\mathsf T}$, because $a^*_k(a_i)=\sum_l\beta_{lk}\alpha_{li}=\delta_{ki}$.  Hence $\|a_1\wedge\cdots\wedge a_N\|_v=|\det P|_v$ and $\|a^*_1\wedge\cdots\wedge a^*_N\|_v=|\det P|_v^{-1}$, and multiplying the logarithms by $-n_v$ and
summing over $v$ gives $\hdeg\Ebar^\vee=-\hdeg\Ebar$.

\emph{The annihilator.}  Let $\pi\colon E\to E/U$ be the projection and
$\pi^{\mathsf T}\colon(E/U)^\vee\to E^\vee$, $\mu\mapsto\mu\circ\pi$; it is injective with image
$U^\perp$.  The lattice of $\overline{E/U}^{\,\vee}$ is $\operatorname{Hom}_{\OK}(\pi(L_E),\OK)$, and
$\mu(\pi(L_E))\subset\OK$ if and only if $\mu\circ\pi\in L_{E^\vee}$; so $\pi^{\mathsf T}$ maps this
lattice onto $L_{E^\vee}\cap U^\perp$, the lattice of $U^\perp$.  At an archimedean place $v$, write
$x\in E_v$ as $x=x'+x''$ with $x'\in U_v$ and $x''$ orthogonal to $U_v$; the quotient norm is
$\|\pi(x)\|_v=\|x''\|_v\le\|x\|_v$, with equality when $x=x''$.  Hence for $\mu\in(E/U)_v^\vee$
\[
 \sup_{x\ne0}\frac{|\mu(\pi(x))|}{\|x\|_v}=\sup_{\xi\ne0}\frac{|\mu(\xi)|}{\|\xi\|_v},
\]
the supremum on the right over $\xi\in(E/U)_v$: $\pi^{\mathsf T}$ preserves the dual norms, hence,
by polarization, the inner products.  So $\pi^{\mathsf T}$ maps an orthonormal basis to an
orthonormal basis at every archimedean place and a lattice basis to a lattice basis at every
finite place, and $|\det\pi^{\mathsf T}|_v=1$ for all $v$.  By (b), by the degree of a dual applied
to $\overline{E/U}$, and by (a) for $U\subset E$,
\[
 \Delta(U^\perp)=\Delta\bigl(\overline{E/U}^{\,\vee}\bigr)=-\Delta\bigl(\overline{E/U}\bigr)
 =\Delta(U)-\Delta(\Ebar).
\]

(d) is the formula for the determinant of a Kronecker product.
\end{proof}

\subsection{Root lattices and their supports}
Let $d\ge2$ and $m=d+1$.  Let $H_d=\{x\in K^m:\sum x_i=0\}$, with $e_1,\dots,e_m$ the standard vectors of $K^m$.  For $I\subset\{1,\dots,m\}$ write $A_I=H_d\cap K^I$, the zero-sum vectors supported in $I$; $\dim A_I=|I|-1$ for
$I\ne\varnothing$.  The bundle $\Ebar_d$ has $E_d=H_d$, lattice $\{x\in\Z^m\otimes\OK:\sum x_i=0\}$, and at each archimedean place the inner product $\|x\|^2=w\sum_i|x_i|^2$, $w=(d+1)^{-1/d}$.  Its covolume is one:
the vectors $e_i-e_1$, $2\le i\le m$, form a basis of the lattice, and their Gram matrix is $w(I_d+J)$, with $J$ the all-ones matrix, of determinant $w^d(d+1)=1$.  So $\Delta(\Ebar_d)=0$.
We write $p^{(d)}_t$ for the numbers~\eqref{eq:price}.

\begin{lemma}[supports]\label{lem:support}
For $I\subset\{1,\dots,m\}$ with $|I|=t+1\ge2$, $\Delta(A_I)=p^{(d)}_t$.  The sequence $p^{(d)}_t$ is strictly concave: $2p^{(d)}_t-p^{(d)}_{t-1}-p^{(d)}_{t+1}=\tfrac12\log\frac{(t+1)^2}{t(t+2)}>0$ for $1\le t\le d-1$.
\end{lemma}

\begin{proof}
The vectors $e_i-e_{i_0}$, $i\in I\setminus\{i_0\}$, form a basis of the lattice $L\cap A_I$, with Gram matrix $w(I_t+J)$ of determinant $w^t(t+1)$.  Hence $\Delta(A_I)=\tfrac12\log(w^t(t+1))=\tfrac12(\log(t+1)-\tfrac td\log(d+1))$.  The second difference is computed from this formula.
\end{proof}

The dual bundle $\Ebar_d^\vee$ also has covolume one.  By \Cref{lem:basic}(c), the annihilator of $A_I$ in $E_d^\vee$ has $\Delta=\Delta(A_I)-\Delta(\Ebar_d)=p^{(d)}_{|I|-1}$, and has dimension $d-|I|+1$.

\begin{definition}[flag bases]\label{def:flagbasis}
Let $\Ebar$ be a letter of the word, of rank $d$, with price sequence $q=(q_0,\dots,q_d)$, $q_0=0$.  A \emph{flag basis} of $\Ebar$ is a $\Z$-basis $g_1,\dots,g_d$ of the lattice $L_E\cap(E\otimes\Q)$ (with $E=E_d$ or $E_d^\vee$, over $\Q$) such that $\Lambda_t=\operatorname{span}_\Q(g_1,\dots,g_t)$ has $\Delta(\Lambda_t)=q_t$ for $0\le t\le d$.
For a primal letter choose an ordering $\sigma$ of $\{1,\dots,m\}$ and put $g_t=e_{\sigma(t+1)}-e_{\sigma(1)}$; then $\Lambda_t=A_{\{\sigma(1),\dots,\sigma(t+1)\}}$, and $\Delta(\Lambda_t)=p^{(d)}_t$ by \Cref{lem:support}.  For a dual letter let $\Lambda_t$ be the annihilator of $A_{\{\sigma(1),\dots,\sigma(d-t+1)\}}$ (for $t=d$ this is the whole dual), which has $\Delta(\Lambda_t)=p^{(d)}_{d-t}=q_t$; the subspaces $\Lambda_t$ form a flag of saturated sublattices, so the lattice has a $\Z$-basis adapted to it.
\end{definition}

\begin{lemma}[flag spans]\label{lem:flagprice}
Let $\Ebar_1,\dots,\Ebar_n$ be a word with flag bases $(g^{(j)}_t)$, and for $u\in\Pi$ let $g_u=g^{(1)}_{u_1}\otimes\cdots\otimes g^{(n)}_{u_n}$.  For every down-set $D\subset\Pi$ the span $W_D$ of $\{g_u:u\in D\}$ satisfies $\Delta(W_D\otimes K)=B(D)$ for every number field $K$.
\end{lemma}

\begin{proof}
By base change we take $K=\Q$.  The $g_u$ form a $\Z$-basis of the lattice of the tensor product, so the lattice of $W_D$ is spanned by $\{g_u:u\in D\}$.  Let $g^{(j)\perp}_t$ be the Gram--Schmidt vectors of $(g^{(j)}_t)_t$; since the lattice of $\Lambda_t$ is spanned by $g_1,\dots,g_t$, $\prod_{s\le t}\|g^{(j)\perp}_s\|=\exp\Delta(\Lambda_t)$, so
$\log\|g^{(j)\perp}_t\|=q^{(j)}_t-q^{(j)}_{t-1}=:\delta^{(j)}_t$.  The vectors $g^\perp_u=\bigotimes_jg^{(j)\perp}_{u_j}$ are pairwise orthogonal, and $g_u=g^\perp_u+\sum_{u'<u}c_{u,u'}g^\perp_{u'}$.  Since $D$ is a down-set, the matrix expressing $(g_u)_{u\in D}$ in terms of $(g^\perp_u)_{u\in D}$ is triangular with ones on the diagonal for a linear extension of the order, so $\bigwedge_{u\in D}g_u=\bigwedge_{u\in D}g^\perp_u$, and
\[
 \Delta(W_D)=\sum_{u\in D}\sum_{j=1}^n\delta^{(j)}_{u_j}.
\]
Group the points of $D$ by the lines in direction $j$: $D\cap\ell=\{u:u_j\le k\}$ for some $k$, so the inner sum over $D\cap\ell$ is $q^{(j)}_k-q^{(j)}_0=q^{(j)}_{|D\cap\ell|}$.  This is $B(D)$.
\end{proof}

\section{Line prices and compression}
\label{sec:comb}

In this section $q^{(1)},\dots,q^{(n)}$ are concave sequences $q^{(j)}\colon\{0,\dots,d_j\}\to\R$, $B(T)=\sum_j\sum_{\ell\parallel j}q^{(j)}_{|T\cap\ell|}$ for $T\subset\Pi$, and $\beta(r)=\min_{|T|=r}B(T)$.  For real vectors $x,y\in\R^N$ with equal sums, $x$ \emph{majorizes} $y$ if the sum of the $k$ largest entries of $x$ is at least that of $y$ for every $k$.

\begin{lemma}[Karamata; Gale--Ryser]\label{lem:karamata}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x$ majorizes $y$ and $\varphi$ is concave on an interval containing all entries, then $\sum\varphi(x_i)\le\sum\varphi(y_i)$.
\item If $M$ is a $0/1$ matrix with column sums $c_1,\dots,c_a$, then the vector of row sums is majorized by the conjugate $c^*$ of $c$ (that is, $c^*_s=\#\{i:c_i\ge s\}$).  The vector $c^*$ is the vector of row sums of the matrix obtained by moving the ones of each column to the top, and the two vectors of row sums are rearrangements of each other if and only if the supports of the columns of $M$ form a chain.
\item Let $q$ be a strictly concave sequence on $\{0,\dots,d\}$ and let $x,y$ be integer vectors of equal length with entries in $\{0,\dots,d\}$, $x$ majorizing $y$.  Then $\sum q(x_i)\le\sum q(y_i)$, with equality if and only if $x$ is a rearrangement of $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is Karamata's inequality~\cite{HLP}; we recall the proof. Let $x_1\ge\dots\ge x_N$ and $y_1\ge\dots\ge y_N$ be the entries in decreasing order and $S_k=\sum_{i\le k}(x_i-y_i)$, so that $S_k\ge0$ and $S_N=0$. Let $i_1<\dots<i_p$ be the indices with $x_i\ne y_i$, put $\gamma_l=(\varphi(x_{i_l})-\varphi(y_{i_l}))/(x_{i_l}-y_{i_l})$ and $\tau_l=S_{i_l}$, $\tau_0=0$. The slope of a chord of a concave function does not increase when an endpoint moves to the right (one endpoint at a time, in an order for which the intermediate chord is not degenerate; such an order exists because $x_{i_l}\ne y_{i_l}$), so $\gamma_1\le\dots\le\gamma_p$. Since $\tau_l-\tau_{l-1}=x_{i_l}-y_{i_l}$ and $\tau_p=S_N=0$,
\[
\sum_i\bigl(\varphi(x_i)-\varphi(y_i)\bigr)=\sum_{l=1}^p\gamma_l(\tau_l-\tau_{l-1})=\sum_{l=1}^{p-1}(\gamma_l-\gamma_{l+1})\tau_l\le0 .
\]
(b) The sum of the $k$ largest row sums is the number of ones in $k$ rows, which is at most $\sum_i\min(c_i,k)=c^*_1+\dots+c^*_k$.  Moreover $\sum_{\text{rows}}(\text{row sum})^2$ counts pairs of columns, with multiplicity, whose supports meet in each row: it equals $\sum_{i,i'}|\operatorname{supp}_i\cap\operatorname{supp}_{i'}|\le\sum_{i,i'}\min(c_i,c_{i'})=\sum_s(c^*_s)^2$, with equality iff all pairs of supports are nested, since $|S\cap S'|\le\min(|S|,|S'|)$ with
equality exactly when $S\subset S'$ or $S'\subset S$.  Let $R$ be the number of rows.  The row-sum
vector $y$ and $c^*=(c^*_1,\dots,c^*_R)$ are integer vectors of length $R$ with entries in
$\{0,\dots,a\}$, they have the same sum (the number of ones of $M$), and $c^*$ majorizes $y$.
Apply~(c), whose proof below uses only~(a), to the strictly concave sequence $q(t)=-t^2$ on
$\{0,\dots,a\}$: $\sum_iy_i^2\le\sum_s(c^*_s)^2$, with equality if and only if $y$ is a
rearrangement of $c^*$.  Hence, if the supports form a chain, the two sums of squares are equal
and $y$ is a rearrangement of $c^*$; conversely, if $y$ is a rearrangement of $c^*$, the two sums
of squares are equal, and by the equality case above all pairs of supports are nested.  (c) Put $c_k=2q_k-q_{k-1}-q_{k+1}>0$ for $1\le k\le d-1$.  Then $q_t=q_0+\alpha t+\sum_kc_k\min(t,k)$ for $0\le t\le d$ and some constant $\alpha$ (both sides have the same second differences and values at $t=0,1$), so $\sum q(x_i)=\text{const}+\sum_kc_k\bigl(\sum x_i-\sum(x_i-k)_+\bigr)$.  Majorization gives $\sum(x_i-k)_+\ge\sum(y_i-k)_+$, by (a) for the convex function $(\cdot-k)_+$; this yields the inequality.  If equality holds, then $\sum(x_i-k)_+=\sum(y_i-k)_+$ for $1\le k\le d-1$, and also for $k=0$ (equal sums) and $k=d$ (both zero); so the numbers $\#\{i:x_i\ge k\}=\sum(x_i-k+1)_+-\sum(x_i-k)_+$, being differences of consecutive terms of these sequences, agree with those of $y$.
\end{proof}

For $T\subset\Pi$ and $1\le j\le n$ let $\kappa_j(T)$ be the \emph{compression in the direction $j$}: the set obtained by replacing, on every line $\ell$ in the direction $j$, $T\cap\ell$ by the initial segment of $\ell$ (with respect to the coordinate $j$) with $|T\cap\ell|$ elements.

The following lemma is the pushing-down lemma of Ahlswede and
Cai~\cite[Part~I, Lemma~2]{AhlswedeCai}, applied to the set functions
$A\mapsto q^{(j)}_0-q^{(j)}_{|A|}$ on $\{1,\dots,d_j\}$; we include the short proof.

\begin{lemma}[compression]\label{lem:compress}
$B(\kappa_j(T))\le B(T)$ and $|\kappa_j(T)|=|T|$.  Consequently $\beta(r)=\min\{B(D):D\text{ a down-set},|D|=r\}$.
\end{lemma}

\begin{proof}
Lines in the direction $j$ meet $T$ and $\kappa_j(T)$ in the same number of points.  Let $k\ne j$.  Every line in the direction $k$ lies in exactly one \emph{plane} $P$ obtained by fixing all coordinates except the $j$-th and the $k$-th; $P\cong\{1,\dots,d_j\}\times\{1,\dots,d_k\}$.  Write $T\cap P$ as a $0/1$ matrix whose columns are indexed by the coordinate $k$, so that the column sums are the counts on the lines in direction $j$, and the rows (indexed by the coordinate $j$) are the lines in the direction $k$.  Compression moves the ones of each column to the top and so replaces the row sums by $c^*$.  By \Cref{lem:karamata}(b) and (a), $\sum_{\text{rows}}q^{(k)}(\text{row sum})$ does not increase.  Summing over $P$ and $k$ gives the inequality.

A subset is a down-set if and only if it meets every line in an initial segment, i.e.\ if it is fixed by all $\kappa_j$.  The potential $\sum_{u\in T}\sum_ju_j$ decreases strictly under every compression that changes $T$, so iterating the compressions ends at a down-set $D$ with $|D|=|T|$ and $B(D)\le B(T)$.
\end{proof}

\section{The inequality for one tensor factor}
\label{sec:onestep}

Fix $d\ge2$, $m=d+1$, the letter $\Ebar=\Ebar_d$ with $w=(d+1)^{-1/d}$, and put $a=w^{-1}=(d+1)^{1/d}$, so $\log a=\frac1d\log(d+1)$.  Let $\Fbar$ be any Hermitian vector bundle over $\operatorname{Spec}\OK$, $f=\dim F$, and let $W\subset E\otimes F$ be a $K$-subspace of dimension $r$.  Let $P_d(s)=\tfrac12(\log(1+s)-\tfrac sd\log(d+1))$ for $s\ge0$; it is concave and $P_d(t)=p^{(d)}_t$ for integers $0\le t\le d$.

\subsection{The relation space}
\label{sec:relspace}
Let $x_i\colon E\to K$ be the $i$-th coordinate, and put $V_i=(x_i\otimes\mathrm{id})W\subset F$, $s_i=\dim V_i$.  Let $D=\bigoplus_{i=1}^mV_i$ with the lattice $\bigoplus_i(L_F\cap V_i)$ and, at an archimedean place, the inner product $\|(v_i)\|^2=w\sum_i\|v_i\|_F^2$.  The map $w\mapsto((x_i\otimes\mathrm{id})w)_i$ embeds $W$ in $D$; since $L_E\otimes L_F=\ker(L_F^m\to L_F)$ (the sequence $0\to L_E\to\OK^m\to\OK\to0$ splits), the structure induced on $W$ from $D$ is the structure induced from $E\otimes F$.  Let $Q=D/W$ with the quotient structure, $b=\dim Q=\sum s_i-r$, let $g_i\colon V_i\to Q$ be the inclusion followed by the quotient map, and $Y_i=g_i(V_i)$.  Addition $D\to F$ vanishes on $W$ (elements of $E\otimes F$ have zero coordinate sum), so it induces a linear map $h_Q\colon Q\to F$ with $h_Qg_i=\mathrm{id}_{V_i}$.

\begin{lemma}\label{lem:relspace}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g_i$ is injective, so $\dim Y_i=s_i$, and $h_Q$ is injective on each $Y_i$; $Q=\sum_iY_i$.
\item $Y_i\subset\sum_{l\ne i}Y_l$ for each $i$.
\item At every archimedean place, $\sum_ig_ig_i^*=I_Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $g_i(v)=0$, then the vector with $v$ in the $i$-th place and zeros elsewhere lies in $W$; its coordinate sum $v$ is zero.  The rest follows from $h_Qg_i=\mathrm{id}$.  (b) Let $v\in V_i$, and choose $w\in W$ with $x_iw=v$; the image of $w\in D$ in $Q$ is zero, so $g_i(v)=-\sum_{l\ne i}g_l(x_lw)$.  (c) The orthogonal sum structure of $D$ makes $\sum_i\iota_i\iota_i^*=I_D$, where $\iota_i\colon V_i\to D$ is the inclusion, and $g_i=\pi\iota_i$ for the orthogonal projection $\pi\colon D\to Q\cong W^\perp$.  Here the adjoint $g_i^*$ is taken for the inner product that $V_i$ carries as a summand of $D$, namely $w\|\cdot\|_F^2$.
\end{proof}

Let $\pi=(\pi_1,\dots,\pi_m)$ be an ordering of $\{1,\dots,m\}$.  For $0\le k<m$ put $X_k=\sum_{l\le k}Y_{\pi_l}$ and, for $i=\pi_{k+1}$,
\[
  B^\pi_i(W)=g_i^{-1}(X_k)\subset V_i,\qquad t_i=\dim V_i/B^\pi_i(W).
\]

\begin{lemma}\label{lem:B}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B_i^\pi(W)$ is the set of $x_iw$ for those $w\in W$ whose coordinates vanish outside $\{\pi_1,\dots,\pi_{k+1}\}$.  In particular $W\subset W'$ implies $B_i^\pi(W)\subset B_i^\pi(W')$, and $B^\pi_{\pi_1}(W)=0$.
\item $\sum_it_i=b$ and $\sum_i\dim B^\pi_i(W)=r$.
\item $g_i$ induces an isomorphism $\bar g_i\colon V_i/B_i^\pi\to(X_k+Y_i)/X_k$.
\item If $i=\pi_m$ then $B_i^\pi=V_i$.  If $h_Q$ is injective, then for $\pi=(j,i,\dots)$ one has $B_i^\pi=V_i\cap V_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $w\in W$ is supported on the first $k+1$ coordinates in the order $\pi$ and $v=x_iw$, then $g_i(v)=-\sum_{l\le k}g_{\pi_l}(x_{\pi_l}w)\in X_k$.  Conversely, if $g_i(v)=\sum_{l\le k}g_{\pi_l}(v_l)$ with $v_l\in V_{\pi_l}$, the vector with $v$ at $i$ and $-v_l$ at $\pi_l$ maps to $0$ in $Q$, so lies in $W$.  (b) The $t_i$ are the dimensions of the successive quotients of the flag $X_0\subset X_1\subset\cdots\subset X_m=Q$ (using (c)), so they add up to $b$; then $\sum\dim B_i=\sum s_i-b=r$.  (c) is clear from $g_i$ injective.  (d) For the last row, $X_{m-1}\supset Y_i$ by \Cref{lem:relspace}(b).  If $\pi=(j,i,\dots)$, then $v\in B_i$ iff $g_iv=g_jv'$ for some $v'\in V_j$; applying $h_Q$ gives $v=v'$, so $v\in V_i\cap V_j$, and conversely for $v\in V_i\cap V_j$ we have $h_Q(g_iv-g_jv)=0$, so $g_iv=g_jv$ if $h_Q$ is injective.
\end{proof}

\begin{proposition}[determinant identity]\label{prop:detid}
For every ordering $\pi$,
\[
 \Delta(W)=\sum_{i=1}^m\Delta_F(B_i^\pi)-\frac r2\log a-\sum_{v\in M_K}n_v\sum_{i=1}^m\log|\det\bar g_i|_v ,
\]
where $\bar g_i$ is taken with respect to the quotient structure of $V_i/B_i^\pi$ from the structure of $D$, and the structure of $(X_k+Y_i)/X_k$ induced from the quotient $Q/X_k$.  At a finite place $\log|\det\bar g_i|_v\le0$.
\end{proposition}

\begin{proof}
Multiplying the inner products of a bundle by $w$ at all archimedean places changes $\Delta$ of a subspace $U$ by $\frac12\dim U\log w$ (the sum of the $n_v$ over archimedean places is one).  So the weighted structure on a subspace $U\subset V_i$ has $\Delta_w(U)=\Delta_F(U)-\frac12\dim U\log a$.  By \Cref{lem:basic}(a), $\Delta(D)=\sum_i\Delta_w(V_i)=\Delta(W)+\Delta(Q)$, and $\Delta(Q)=\sum_i\Delta((X_k+Y_i)/X_k)$ along the flag.  By \Cref{lem:basic}(b),(a), $\Delta((X_k+Y_i)/X_k)=\Delta_w(V_i/B_i)+\sum_vn_v\log|\det\bar g_i|_v=\Delta_w(V_i)-\Delta_w(B_i)+\sum_vn_v\log|\det\bar g_i|_v$.  Subtract, and use $\sum\dim B_i=r$.  At a finite place, $\bar g_i$ maps the lattice of $V_i/B_i$ (the image of $L_F\cap V_i$) into the lattice of $(X_k+Y_i)/X_k$ (the image of the lattice of $D$ in $Q$).
\end{proof}

\subsection{The density filtration}
For $r=0$ there is nothing to prove.  If $r>0$ then $Q\ne0$, since $Q=0$ would give $Y_i=0$, hence $V_i=0$ for all $i$ by \Cref{lem:relspace}(a), hence $W=0$.
For a subspace $H\subset Q$ put $R(H)=\sum_{i=1}^m\dim(Y_i\cap H)$.  Since $(Y_i\cap H)+(Y_i\cap H')\subset Y_i\cap(H+H')$ and $(Y_i\cap H)\cap(Y_i\cap H')=Y_i\cap H\cap H'$, $R$ is supermodular:
$R(H+H')+R(H\cap H')\ge R(H)+R(H')$.  For $H\ne0$ the \emph{density} is $R(H)/\dim H$.

\begin{lemma}[density filtration]\label{lem:HN}
If $Q\ne0$ there is a filtration $0=H_0\subsetneq H_1\subsetneq\cdots\subsetneq H_k=Q$ such that, writing $Q_\alpha=H_\alpha/H_{\alpha-1}$, $b_\alpha=\dim Q_\alpha$, $Z_{i\alpha}=((Y_i\cap H_\alpha)+H_{\alpha-1})/H_{\alpha-1}\subset Q_\alpha$ and $u_\alpha=\sum_i\dim Z_{i\alpha}/b_\alpha$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\sum_i\dim(Z_{i\alpha}\cap L)\le u_\alpha\dim L$ for every subspace $L\subset Q_\alpha$;
\item the $Z_{i\alpha}$ span $Q_\alpha$, so $1\le u_\alpha\le m$;
\item $u_1>u_2>\dots>u_k$.
\end{enumerate}
We have $\sum_\alpha b_\alpha=b$, $\sum_i\dim Y_i=\sum_\alpha b_\alpha u_\alpha$, hence $r=\sum_\alpha b_\alpha(u_\alpha-1)$.
\end{lemma}

\begin{proof}
Let $u_1$ be the maximum of the densities of nonzero subspaces of $Q$; it is positive since $R(Q)>0$.  If $H,H'$ attain it, then supermodularity gives $R(H+H')\ge u_1(\dim H+\dim H'-\dim(H\cap H'))=u_1\dim(H+H')$ (with $R(H\cap H')\le u_1\dim(H\cap H')$, trivially if $H\cap H'=0$), so $H+H'$ attains it; let $H_1$ be the largest maximizer.  For $H\supset H_1$ the modular law gives $\dim((Y_i+H_1)/H_1\cap H/H_1)=\dim(Y_i\cap H)-\dim(Y_i\cap H_1)$, so the corresponding function for the quotient $Q/H_1$ and the images of the $Y_i$ is $R(H)-R(H_1)$; a subspace of $Q/H_1$ of density $\ge u_1$ would pull back to a maximizer larger than $H_1$.  So the maximal density of the quotient is strictly smaller than $u_1$.  Iterate on the quotient (the images $(Y_i+H_{\alpha-1})/H_{\alpha-1}$ intersect $Q_\alpha$ in $Z_{i\alpha}$, by the modular law).  (i) is the maximality of the density $u_\alpha$ applied to $L\subset Q_\alpha$.  (ii) If the span $L$ of the $Z_{i\alpha}$ were a proper subspace of $Q_\alpha$, then $\sum_i\dim(Z_{i\alpha}\cap L)=u_\alpha b_\alpha>u_\alpha\dim L$, contradicting (i).  (iii) is the strict decrease.  The identities are dimension counts, using $\dim Z_{i\alpha}=\dim(Y_i\cap H_\alpha)-\dim(Y_i\cap H_{\alpha-1})$.
\end{proof}

\subsection{The entropy inequality}

\begin{lemma}[entropy]\label{lem:entropy}
Let $v$ be an archimedean place, and let $\pi$ be a uniformly random ordering.  Then
\[
 \Prob_\pi\sum_{i=1}^m\bigl(-2\log|\det\bar g_i^\pi|_v\bigr)\ \ge\ \sum_\alpha b_\alpha\log u_\alpha .
\]
More precisely, for $A\subset\{1,\dots,m\}$ proper put $X=\sum_{l\in A}Y_l$, let $H'_\alpha=(H_\alpha+X)/X$, $b'_\alpha=\dim H'_\alpha/H'_{\alpha-1}$ and, for $i\notin A$ (and $d_{i\alpha}=0$ for $i\in A$), $d_{i\alpha}=\dim(Y_i'\cap H'_\alpha)-\dim(Y_i'\cap H'_{\alpha-1})$ with $Y_i'=(Y_i+X)/X$.  Put
\[
 \lambda_A=\sum_{i,\alpha}d_{i\alpha}-\sum_\alpha u_\alpha b'_\alpha.
\]
Then $\lambda_A\ge0$, and if equality holds in the displayed inequality, then $\lambda_A=0$ for every proper subset $A$.
\end{lemma}

\begin{proof}
We work at the place $v$, so all spaces are Hermitian spaces over $\R$ or $\C$ (ranks, and the subspaces $H_\alpha,Y_i$, are base-changed from $K$).

\emph{Step 1: the loss is non-negative.}  The quotient map $Q_\alpha\to H'_\alpha/H'_{\alpha-1}$ is surjective with kernel $N_\alpha$ of dimension $b_\alpha-b'_\alpha$; $N_\alpha$ is defined over $K$, since $X$, $H_{\alpha-1}$ and $H_\alpha$ are, so \Cref{lem:HN}(i) applies to $L=N_\alpha$.  The image of $Z_{i\alpha}$ lies in the image of $(Y_i'\cap H'_\alpha)$ in $H'_\alpha/H'_{\alpha-1}$, which has dimension $d_{i\alpha}$.  So $d_{i\alpha}\ge\dim Z_{i\alpha}-\dim(Z_{i\alpha}\cap N_\alpha)$ and, by \Cref{lem:HN}(i),(ii)
\begin{equation}
\sum_id_{i\alpha}\ge u_\alpha b_\alpha-u_\alpha(b_\alpha-b'_\alpha)=u_\alpha b'_\alpha .
\label{eq:loss}
\end{equation}
Summing over $\alpha$ gives $\lambda_A\ge0$.

\emph{Step 2: the frame.}  Let $P$ be the orthogonal projection of $Q$ onto $X^\perp\cong Q/X$.  Then $Pg_i=0$ for $i\in A$, $\ker(Pg_i)=B_i=g_i^{-1}(X)$ for $i\notin A$, and by \Cref{lem:relspace}(c), $\sum_{i\notin A}(Pg_i)(Pg_i)^*=I_{X^\perp}$.  For $i\notin A$ choose an orthonormal basis $(e_s)$ of $V_i/B_i\cong B_i^\perp$ adapted to the filtration by the preimages of the $H'_\alpha$ under $\bar g_i$, with $d_{i\alpha}$ vectors $e_s$ in the $\alpha$-th layer, and put $z_s=\|\bar g_ie_s\|^2>0$ and $\alpha(s)=\alpha$.  Then $\sum_{i\notin A,s}|\bar g_ie_s\rangle\langle\bar g_ie_s|=I_{X^\perp}$.  For the sub-family with $\alpha(s)\le\alpha$, whose images lie in $H'_\alpha$, the operator sum is at most $I$ and has range in $H'_\alpha$, so $\sum_{\alpha(s)\le\alpha}z_s\le\dim H'_\alpha=\sum_{\lambda\le\alpha}b'_\lambda$.  Since $u_\alpha$ decreases, Abel summation gives
\begin{equation}
\sum_su_{\alpha(s)}z_s\le\sum_\alpha u_\alpha b'_\alpha.
\label{eq:trace}
\end{equation}

\emph{Step 3.}  Hadamard's inequality gives $|\det\bar g_i|\le\prod_s\sqrt{z_s}$, and $-\log z\ge\log u+1-uz$ for $z,u>0$ (tangent line of $-\log$ at $1/u$).  Hence
\[
 \sum_{i\notin A}(-2\log|\det\bar g_i|)\ge\sum_s\bigl(\log u_{\alpha(s)}+1-u_{\alpha(s)}z_s\bigr)
 =\sum_\alpha D_\alpha\log u_\alpha+\sum_\alpha D_\alpha-\sum_su_{\alpha(s)}z_s ,
\]
with $D_\alpha=\sum_id_{i\alpha}$.  By \eqref{eq:loss} and \eqref{eq:trace}, $\sum_\alpha D_\alpha-\sum_su_{\alpha(s)}z_s=\lambda_A+(\sum_\alpha u_\alpha b'_\alpha-\sum_su_{\alpha(s)}z_s)\ge\lambda_A\ge0$.  So
\[
 \sum_{i\notin A}(-2\log|\det\bar g_i|)\ge\sum_\alpha D_\alpha\log u_\alpha+\lambda_A,
\]
which, divided by $m-|A|$, says that the conditional expectation of $-2\log|\det\bar g_i|$ over the next row $i$ (uniform on $A^c$), given that the first $|A|$ rows form $A$, is at least the conditional expectation of $\sum_\alpha d_{i\alpha}\log u_\alpha$, plus $\lambda_A/(m-|A|)$.

\emph{Step 4: summing along the ordering.}  Adding the row $i$ to $A$ replaces $X$ by $X+Y_i$ and the filtration on $Q/X$ by that on $Q/(X+Y_i)$; since $H'_\alpha/(Y_i'\cap H'_\alpha)\cong(H_\alpha+X+Y_i)/(X+Y_i)$, the new increments are $b'_\alpha-d_{i\alpha}$.  Starting from $b'_\alpha=b_\alpha$ ($A=\varnothing$) and ending at $0$ ($X=Q$), the numbers $d_{i\alpha}$ chosen along any complete ordering add up to $b_\alpha$ for every $\alpha$.  Summing the conditional inequalities over the steps $|A|=0,\dots,m-1$ proves the inequality of the lemma.  If it is an equality, every term $\lambda_A/(m-|A|)$ (each proper subset $A$ occurs as a prefix with positive probability) vanishes.
\end{proof}

\begin{corollary}\label{cor:entropy}
$2\bigl(\Delta(W)-\Prob_\pi\sum_i\Delta_F(B_i^\pi)\bigr)\ge2\sum_\alpha b_\alpha P_d(u_\alpha-1)$.
\end{corollary}

\begin{proof}
Multiply \Cref{prop:detid} by two, take $\Prob_\pi$, use $\sum_{v\mid\infty}n_v=1$, \Cref{lem:entropy}, and the finite-place terms $-2n_v\log|\det\bar g_i|_v\ge0$:
$2(\Delta(W)-\Prob\sum\Delta_F(B_i))\ge-r\log a+\sum_\alpha b_\alpha\log u_\alpha$.  Insert $r=\sum b_\alpha(u_\alpha-1)$ and $\log a=\frac1d\log(d+1)$.
\end{proof}

\subsection{The rank comparison}
Let $Y$ be a finite set with $|Y|=f$.  A \emph{chart} on $F$ with values in $Y$ is a map $\eta$ from the $K$-subspaces of $F$ to the subsets of $Y$ such that $|\eta(U)|=\dim U$ and $U\subset U'\Rightarrow\eta(U)\subset\eta(U')$.

\begin{lemma}[rank comparison]\label{lem:rank}
Let $\eta$ be a chart on $F$, $\pi$ an ordering, $T_i=\eta(B_i^\pi(W))$ and $\nu_y=\#\{i:y\in T_i\}$ for $y\in Y$.  Then $\nu_y\le d$ and
\[
 \sum_{y\in Y}p^{(d)}_{\nu_y}\le\sum_\alpha b_\alpha P_d(u_\alpha-1).
\]
\end{lemma}

\begin{proof}
$\nu_y\le d$ because $T_{\pi_1}=\emptyset$.  Fix $H=H_\alpha$.  For a row $i$ let $X_{<i}$ be the sum of the $Y_l$ for the rows $l$ preceding $i$.  If $\xi\in Y_i\cap H\cap X_{<i}$ then $h_Q(\xi)\in B_i\cap h_Q(H)$, since $h_Q(\xi)=v$ where $\xi=g_iv$ and $g_iv\in X_{<i}$; and $h_Q$ is injective on $Y_i$.  Hence $\dim(B_i\cap h_Q(H))\ge\dim(Y_i\cap H\cap X_{<i})$.  Also $\dim(Y_i\cap H)-\dim(Y_i\cap H\cap X_{<i})\le\dim(Y_i\cap H)-\dim\bigl((Y_i\cap H)\cap\sum_{l<i}(Y_l\cap H)\bigr)$, the increment of $\dim\sum_{l\le i}(Y_l\cap H)$, and these increments add up to at most $\dim H$.  Thus
\[
 \sum_i\dim(B_i\cap h_Q(H))\ge\sum_i\dim(Y_i\cap H)-\dim H=\sum_{\lambda\le\alpha}b_\lambda(u_\lambda-1).
\]
Now $\eta(h_Q(H))\subset Y$ has at most $\dim H$ elements, $\eta(B_i\cap h_Q(H))\subset T_i\cap\eta(h_Q(H))$ and $|\eta(B_i\cap h_Q(H))|=\dim(B_i\cap h_Q(H))$; so the sum of the $\dim H$ largest values among the $\nu_y$ is at least $\sum_{\lambda\le\alpha}b_\lambda(u_\lambda-1)$.  The $T_i$ lie in $\eta(h_Q(Q))$, so at most $b$ of the $\nu_y$ are nonzero, and $\sum_y\nu_y=\sum\dim B_i=r=\sum_\alpha b_\alpha(u_\alpha-1)$.

Pad $\nu$ and the vector $v$ (in which $u_\alpha-1$ appears $b_\alpha$ times, in decreasing order since $u_\alpha$ decreases) by zeros to a common length.  The partial sums $S(k)$ of the decreasing rearrangement of $\nu$ form a concave function of $k$, and at $k=\sum_{\lambda\le\alpha}b_\lambda=\dim H_\alpha$ it is at least the partial sum of $v$.  Between these points the partial sums of $v$ are linear, so $S(k)\ge$ (partial sums of $v$) for every $k$, with equality at the end; that is, $\nu$ majorizes $v$.  Since $P_d$ is concave and $P_d(0)=0$, Karamata's inequality gives $\sum_yP_d(\nu_y)\le\sum_\alpha b_\alpha P_d(u_\alpha-1)$, and $P_d(\nu_y)=p^{(d)}_{\nu_y}$.
\end{proof}

\begin{proposition}[one-step inequality, primal letter]\label{prop:onestep}
For every chart $\eta$ on $F$ with values in $Y$,
\[
 \Delta(W)\ge\Prob_\pi\Bigl[\sum_{i=1}^m\Delta_F(B_i^\pi(W))+\sum_{y\in Y}p^{(d)}_{\nu_y}\Bigr],\qquad \nu_y=\#\{i:y\in\eta(B_i^\pi(W))\}.
\]
\end{proposition}

\begin{proof}
Combine \Cref{cor:entropy} and \Cref{lem:rank}.
\end{proof}

\subsection{Dual letters}
\label{sec:dualstep}
Let $W\subset E^\vee\otimes F$ have dimension $r$, so $W^\perp\subset E\otimes F^\vee$ has dimension $df-r$; put $C_i^\pi(W)=\bigl(B_i^\pi(W^\perp)\bigr)^\perp\subset F$.  By \Cref{lem:B}, $C_i^\pi(W)$ is monotone in $W$, $C_{\pi_1}^\pi=F$, and $\sum_{i\ne\pi_1}\dim C_i^\pi=df-(df-r)=r$.

\begin{proposition}[one-step inequality, dual letter]\label{prop:onestepdual}
For every chart $\eta$ on $F$ with values in $Y$ ($|Y|=f$),
\[
 \Delta(W)\ge\Prob_\pi\Bigl[\sum_{i\ne\pi_1}\Delta_F(C_i^\pi(W))+\sum_{y\in Y}p^{(d)}_{d-\nu^*_y}\Bigr],\qquad \nu^*_y=\#\{i\ne\pi_1:y\in\eta(C_i^\pi(W))\}.
\]
\end{proposition}

\begin{proof}
By \Cref{lem:basic}(c),(d), $\Delta(W)=\Delta(W^\perp)+d\Delta(F)$, and $\Delta(U)=\Delta(U^\perp)-\Delta(F)$ for $U\subset F^\vee$.  Define a chart on $F^\vee$ by $\eta^\vee(U)=Y\setminus\eta(U^\perp)$; it is monotone and $|\eta^\vee(U)|=f-(f-\dim U)=\dim U$.  Apply \Cref{prop:onestep} to $W^\perp\subset E\otimes F^\vee$ and $\eta^\vee$: with $B_i=B_i^\pi(W^\perp)$, $C_i=B_i^\perp$,
\[
 \Delta(W^\perp)\ge\Prob\Bigl[\sum_i\bigl(\Delta_F(C_i)-\Delta(F)\bigr)+\sum_yp^{(d)}_{\nu_y}\Bigr],\qquad\nu_y=\#\{i:y\notin\eta(C_i)\}.
\]
Here the row $i=\pi_1$ has $B_i=0$, $C_i=F$ and contributes $\Delta_F(F)-\Delta(F)=0$; the other $m-1=d$ terms contribute $-d\Delta(F)$, which cancels against $+d\Delta(F)$.  Finally $\nu_y=d-\nu^*_y$.
\end{proof}

\section{Proof of the value theorem}
\label{sec:value}

Let $w=(\Ebar_1,\dots,\Ebar_n)$ be a word, $d_j$ the rank of $\Ebar_j$, $m_j=d_j+1$, $\Pi=\Pi(w)=\prod_j\{1,\dots,d_j\}$, $w'=(\Ebar_2,\dots,\Ebar_n)$ the word with the first letter removed and $F=E_2\otimes\cdots\otimes E_n$, so that $\dim F=|\Pi(w')|$.  The empty word ($n=0$) has $F=K$ (trivial bundle), $\Pi=\{\ast\}$ and $B=0$.

\subsection{The random charts}
We define by recursion on $n$ a finite probability space $\Omega_w$ and, for every $K$-subspace $W\subset E_1\otimes\cdots\otimes E_n$ and $\omega\in\Omega_w$, a subset $T_\omega(W)\subset\Pi$.  For $n=0$, $\Omega_w$ is a point and $T(0)=\varnothing$, $T(K)=\{\ast\}$.  For $n\ge1$ let $\Omega_w=\mathrm{Sym}(\{1,\dots,m_1\})\times\Omega_{w'}$ with the uniform measure, and for $\omega=(\pi,\omega')$:
\begin{align*}
T_\omega(W)&=\{(k,y)\in\{1,\dots,d_1\}\times\Pi(w'):y\in T_{\omega'}(U_{\pi_{k+1}})\},\\
U_i&=B_i^\pi(W)\ \text{ if $\Ebar_1$ is primal,}\qquad U_i=C_i^\pi(W)\ \text{ if $\Ebar_1$ is dual,}
\end{align*}
where $B_i^\pi$ and $C_i^\pi$ are the subspaces of $F$ of \Cref{sec:onestep}.  The row $\pi_1$ is not used: it has $B_{\pi_1}^\pi=0$, respectively $C_{\pi_1}^\pi=F$.

\begin{lemma}\label{lem:charts}
For every $\omega\in\Omega_w$, $W\mapsto T_\omega(W)$ is a chart: $|T_\omega(W)|=\dim W$, and $W\subset W'$ implies $T_\omega(W)\subset T_\omega(W')$.  Moreover
\[
 B(T_\omega(W))=\sum_{y\in\Pi(w')}q^{(1)}_{\nu_y}+\sum_{k=1}^{d_1}B_{w'}\bigl(T_{\omega'}(U_{\pi_{k+1}})\bigr),\qquad \nu_y=\#\{k:y\in T_{\omega'}(U_{\pi_{k+1}})\},
\]
where $B_{w'}$ is the cost~\eqref{eq:B} of $w'$.
\end{lemma}

\begin{proof}
By induction on $n$, using \Cref{lem:B}, \Cref{sec:dualstep}, and the induction hypothesis for $T_{\omega'}$ (a chart on subspaces of $F$ with values in $\Pi(w')$): $|T_\omega(W)|=\sum_{i\ne\pi_1}\dim U_i=\dim W$, and monotonicity follows from that of $U_i$ and $T_{\omega'}$.  The formula for $B$: the lines of $\Pi$ in the direction $1$ are indexed by $y$, and the number of their points in $T_\omega(W)$ is $\nu_y$; for $j\ge2$ a line in the direction $j$ lies in one of the slices $\{k\}\times\Pi(w')$, where $T_\omega(W)$ is $\{k\}\times T_{\omega'}(U_{\pi_{k+1}})$.  For a dual first letter $\nu_y=\nu^*_y$ and $q^{(1)}_{\nu^*_y}=p^{(d_1)}_{d_1-\nu^*_y}$, as in \Cref{prop:onestepdual}.
\end{proof}

\begin{theorem}[comparison]\label{thm:compare}
For every number field $K$, every word $w$ and every $K$-subspace $W\subset E_1\otimes\cdots\otimes E_n$,
\[
 \Delta(W)\ \ge\ \Phi_w(W):=\Prob_\omega\,B\bigl(T_\omega(W)\bigr)\ \ge\ \beta(\dim W).
\]
\end{theorem}

\begin{proof}
The second inequality holds since $|T_\omega(W)|=\dim W$.  The first is proved by induction on $n$; for $n=0$ both sides are zero.  Let $n\ge1$.  By \Cref{prop:onestep} (or \Cref{prop:onestepdual}) applied with the chart $\eta=T_{\omega'}$ for each $\omega'$, and averaged over $\omega'$,
\[
 \Delta(W)\ge\Prob_\pi\Bigl[\sum_i\Delta_F(U_i)+\Prob_{\omega'}\sum_yq^{(1)}_{\nu_y}\Bigr],
\]
(the sum over $i\ne\pi_1$ in the dual case).  By the induction hypothesis $\Delta_F(U_i)\ge\Phi_{w'}(U_i)=\Prob_{\omega'}B_{w'}(T_{\omega'}(U_i))$.  By the formula of \Cref{lem:charts} the right-hand side is $\Phi_w(W)$.
\end{proof}

\subsection{Attainment and the value theorem}

\begin{theorem}\label{thm:value}
Let $w$ be a word, $0\le r\le|\Pi|$.  For every number field $K$ and every $r$-dimensional $K$-subspace $W$ of $E_1\otimes\cdots\otimes E_n$, $\Delta(W)\ge\beta(r)$.  Moreover
$\beta(r)=\min\{B(D):D\subset\Pi\text{ a down-set},|D|=r\}$, and there is a down-set $D$ with $|D|=r$ such that the span $W_D$ of the products of flag-basis vectors \textup{(\Cref{def:flagbasis})} is defined over $\Q$ and $\Delta(W_D\otimes K)=\beta(r)$ for every $K$.  Consequently the least value of $\Delta$ over $r$-dimensional subspaces defined over $\Qbar$ is $\beta(r)$, and it is attained over $\Q$.
\end{theorem}

\begin{proof}
The lower bound is \Cref{thm:compare}; the formula as a minimum over down-sets is \Cref{lem:compress}, applicable because each $q^{(j)}$ is concave (\Cref{lem:support} and its reversal).  If $D$ is a minimizing down-set, \Cref{lem:flagprice} gives $\Delta(W_D)=B(D)=\beta(r)$.  A subspace defined over $\Qbar$ is defined over a finite extension $K$ of $\Q$, and $\Delta$ is unchanged by base change.
\end{proof}

\begin{remark}
For $n$ equal letters $E_2$, $B(T)=\frac14\log\frac43\,|\partial T|$, and \Cref{thm:value} is the theorem of~\cite{BakerHL} for the hexagonal lattice.  For $n$ equal letters $E_3$, or $n$ equal letters $E_3^\vee$, it is \cite[Theorem~9.13(a)]{BakerHL}.  For one letter and $W\subset E_d$ it states that the least value of $\Delta$ in dimension $r$ is $p^{(d)}_r$, the logarithm of the covolume of the sublattice supported on $r+1$ coordinates.
\end{remark}

\section{Equality: the shape of minimizers}
\label{sec:equality}

In this section every letter is a primal letter $E_d$.  \Cref{thm:compare} suggests the following definition.

\begin{definition}\label{def:tight}
A $K$-subspace $W\subset E_1\otimes\cdots\otimes E_n$ is \emph{tight} (for the word $w$) if $\Delta(W)=\Phi_w(W)$.
\end{definition}

By \Cref{thm:compare}, every $W$ with $\Delta(W)=\beta(\dim W)$ is tight, and for such $W$, $B(T_\omega(W))=\beta(\dim W)$ for every $\omega\in\Omega_w$.  Since the word may be permuted by an isometry and $\beta$ is unchanged, a minimizer of a word is tight for every ordering of its letters.

\subsection{Consequences of tightness}

\begin{lemma}\label{lem:tightstep}
Let $W\subset E\otimes F$ be tight, where $E=E_d$ is the first letter, and use the notation of \Cref{sec:onestep}.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every ordering $\pi$ and every $i$, $B_i^\pi(W)\subset F$ is tight for the word $w'$;
\item for every ordering $\pi$ we have equality in \Cref{lem:rank} for every chart $\eta=T_{\omega'}$, and $\lambda_A=0$ for every proper subset $A\subset\{1,\dots,m\}$, where $\lambda_A$ is the loss of \Cref{lem:entropy}.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof of \Cref{thm:compare} writes $\Delta(W)-\Phi_w(W)$ as the average of non-negative quantities: $\Prob_\pi\sum_i(\Delta_F(B_i^\pi)-\Phi_{w'}(B_i^\pi))$, and, for each $\omega'$, the difference between $\Delta(W)-\Prob_\pi\sum_i\Delta_F(B_i^\pi)$ and $\Prob_\pi\sum_yp_{\nu_y}$; the latter is the sum of the non-negative slack of \Cref{cor:entropy} and the average over $\pi$ of the non-negative slack of \Cref{lem:rank}.  All orderings $\pi$ have positive probability, so (a) and the equality in \Cref{lem:rank} follow.  Equality in \Cref{cor:entropy} forces equality in \Cref{lem:entropy} at every archimedean place, and hence $\lambda_A=0$ for all proper $A$.
\end{proof}

From now on in this subsection $W$ is tight with first letter $E=E_d$, and we use the filtration of \Cref{lem:HN}.  Put $\Gr Q=\bigoplus_\alpha Q_\alpha$ and, for a subspace $X\subset Q$, $\bar X=\gr X=\bigoplus_\alpha\bigl((X\cap H_\alpha)+H_{\alpha-1}\bigr)/H_{\alpha-1}$; then $\dim\bar X=\dim X$, $X\subset X'\Rightarrow\bar X\subset\bar X'$ and $\overline{X\cap X'}\subset\bar X\cap\bar X'$.  Thus $\bar Y_i=\bigoplus_\alpha Z_{i\alpha}$.  For a subspace $U=\bigoplus_\alpha U_\alpha$ of $\Gr Q$ define
\[
 \psi(U)=\sum_\alpha u_\alpha\dim U_\alpha-\sum_i\dim(\bar Y_i\cap U)\ \ge0,
\]
non-negative by \Cref{lem:HN}(i).

\begin{lemma}\label{lem:loss}
For $A\subset\{1,\dots,m\}$ proper and $X=\sum_{l\in A}Y_l$,
$\lambda_A=\psi(\bar X)+\sum_i\bigl(\dim(\bar Y_i\cap\bar X)-\dim(Y_i\cap X)\bigr)$, and both terms are non-negative.  Hence, for tight $W$, $\psi(\bar X)=0$ and $\dim(\bar Y_i\cap\bar X)=\dim(Y_i\cap X)$ for all $i$.  Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\overline{\sum_{i\in A}Y_i}=\sum_{i\in A}\bar Y_i$ for every $A\subset\{1,\dots,m\}$;
\item $\psi(\Gr Q)=0$, and $\psi(\bar Y_i)=0$ for every $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $\sum_{i,\alpha}d_{i\alpha}=\sum_i\dim Y_i'=\sum_i(s_i-\dim(Y_i\cap X))$ and $b'_\alpha=b_\alpha-\dim\bar X_\alpha$, and $\sum_is_i=\sum_\alpha u_\alpha b_\alpha$.  Hence $\lambda_A=\sum_i(s_i-\dim(Y_i\cap X))-\sum_\alpha u_\alpha b_\alpha+\sum_\alpha u_\alpha\dim\bar X_\alpha=\sum_\alpha u_\alpha\dim\bar X_\alpha-\sum_i\dim(Y_i\cap X)$, which is the stated expression.  The second term is non-negative because $\overline{Y_i\cap X}\subset\bar Y_i\cap\bar X$.  For tight $W$, $\lambda_A=0$ by \Cref{lem:tightstep}.

(a) We induct on $|A|$, the case $A=\varnothing$ being trivial.  Let $A=A'\sqcup\{l\}$ and $X'=\sum_{A'}Y_i$.  Then $\sum_A\bar Y_i\subset\overline{X}$, and $\dim\sum_A\bar Y_i=\dim\overline{X'}+\dim\bar Y_l-\dim(\overline{X'}\cap\bar Y_l)=\dim X'+\dim Y_l-\dim(X'\cap Y_l)=\dim X$, using the induction hypothesis and the equality $\dim(\bar Y_l\cap\overline{X'})=\dim(Y_l\cap X')$ just proved.  (b) The first holds since $\sum_i\dim Z_{i\alpha}=u_\alpha b_\alpha$.  For the second take $A=\{i\}$.
\end{proof}

\subsection{Subspaces with vanishing loss}

\begin{lemma}[adapted basis]\label{lem:D}
Let $V$ be a finite-dimensional vector space over a field, $Z_1,\dots,Z_m\subset V$ subspaces, $a_1,\dots,a_m>0$ and $\rho$ real numbers, and
\[
 \psi(U)=\rho\dim U-\sum_ia_i\dim(Z_i\cap U)\qquad(U\subset V).
\]
Assume \textup{(a)} $\psi(U)\ge0$ for all $U$; \textup{(b)} $\psi(V)=0$; \textup{(c)} $\psi(Z_i)=0$ for all $i$.  Then $V$ has a basis $\mathfrak B$ such that every $Z_i$ is spanned by $\mathfrak B\cap Z_i$, and every $e\in\mathfrak B$ satisfies $\sum_{i:e\in Z_i}a_i=\rho$.  Consequently the lattice generated by $Z_1,\dots,Z_m$ in the lattice of subspaces of $V$ is distributive.
\end{lemma}

\begin{proof}
Call $U$ \emph{tight} if $\psi(U)=0$.

\emph{Step 1.}  For subspaces $U,U'$ and $Z$ one has $(Z\cap U)+(Z\cap U')\subset Z\cap(U+U')$ and $(Z\cap U)\cap(Z\cap U')=Z\cap U\cap U'$, so $\dim(Z\cap(U+U'))+\dim(Z\cap U\cap U')\ge\dim(Z\cap U)+\dim(Z\cap U')$, with equality iff $Z\cap(U+U')=(Z\cap U)+(Z\cap U')$.  As $\dim$ is modular and $a_i>0$, $\psi(U+U')+\psi(U\cap U')\le\psi(U)+\psi(U')$.  If $U,U'$ are tight, then by (a) $\psi(U+U')=\psi(U\cap U')=0$ and all $m$ inequalities are equalities:
\begin{equation}
 Z_i\cap(U+U')=(Z_i\cap U)+(Z_i\cap U')\quad\text{for all }i,\ \text{whenever $U,U'$ are tight.}\label{eq:distr}
\end{equation}
So the tight subspaces form a sublattice containing $0$, $V$ and every $Z_i$; in particular $X_R=\bigcap_{i\in R}Z_i$ is tight ($X_\varnothing=V$).

\emph{Step 2.}  We induct on $\dim V$; for $\dim V=0$ take $\mathfrak B=\varnothing$.  Let $\dim V>0$ and let $U$ be a nonzero tight subspace of least dimension.  By Step 1, $Z_i\cap U$ is tight and has dimension $\le\dim U$, so $Z_i\cap U\in\{0,U\}$.  Let $P=\{i:U\subset Z_i\}$.  Then $\psi(U)=0$ reads $(\rho-\sum_{i\in P}a_i)\dim U=0$, so $\sum_{i\in P}a_i=\rho$.

\emph{Step 3.}  For every $R\subset\{1,\dots,m\}$,
\begin{equation}
 \bigcap_{i\in R}(Z_i+U)=X_R+U .\label{eq:star}
\end{equation}
By induction on $|R|$, the case $R=\varnothing$ being trivial.  Let $R=R'\sqcup\{i\}$ and assume~\eqref{eq:star} for $R'$.  If $i\in P$, then $Z_i+U=Z_i\supset U$ and the modular law gives $Z_i\cap(X_{R'}+U)=(Z_i\cap X_{R'})+U=X_R+U$.  If $i\notin P$, the modular law (with $U\subset X_{R'}+U$) gives $(X_{R'}+U)\cap(Z_i+U)=(Z_i\cap(X_{R'}+U))+U$, and by~\eqref{eq:distr} for the tight pair $X_{R'},U$, $Z_i\cap(X_{R'}+U)=(Z_i\cap X_{R'})+(Z_i\cap U)=X_R$, so we get $X_R+U$.

\emph{Step 4.}  Put $V'=V/U$ and $Z'_i=(Z_i+U)/U$.  For $U\subset W'$ the modular law gives $(Z_i+U)\cap W'=(Z_i\cap W')+U$, hence $\dim(Z_i'\cap W'/U)=\dim(Z_i\cap W')-\dim(Z_i\cap U)$.  Therefore $\psi'(W'/U)=\psi(W')-\psi(U)=\psi(W')$.  So (a) holds for $V'$, $\psi'(V')=\psi(V)=0$, and $\psi'(Z'_i)=\psi(Z_i+U)=0$ because a sum of tight subspaces is tight.  By induction $V'$ has a basis $\mathfrak B'$ adapted to the $Z_i'$ in which every vector has pattern sum $\rho$.

\emph{Step 5.}  For $e'\in\mathfrak B'$ let $R(e')=\{i:e'\in Z_i'\}$.  By~\eqref{eq:star}, $e'\in\bigcap_{R(e')}Z_i'=(X_{R(e')}+U)/U$, so $e'$ has a lift $e\in X_{R(e')}$.  Let $\mathfrak B$ consist of a basis of $U$ and one lift of each $e'$; it is a basis of $V$.  A lift $e$ lies in $Z_i$ iff $i\in R(e')$ (if $e\in Z_i$ then $e'\in Z'_i$), and basis vectors of $U$ lie in $Z_i$ iff $i\in P$.  So $\mathfrak B\cap Z_i$ consists of $[i\in P]\dim U$ vectors from $U$ and the lifts of $\mathfrak B'\cap Z_i'$, independent vectors of $Z_i$, whose number is $[i\in P]\dim U+\dim Z_i-\dim(Z_i\cap U)=\dim Z_i$.  So they span $Z_i$.  The pattern sums are $\rho$ by Step 2 and the induction.  Finally sums and intersections of coordinate subspaces of one basis are coordinate subspaces, so the generated lattice is a sublattice of a Boolean algebra.
\end{proof}

\begin{lemma}[strict multiple intersections]\label{lem:Dprime}
Let $Q$ carry a finite filtration and let $(Y_i)_{i\in I}$ be subspaces such that \textup{(i)} $\overline{\sum_{i\in A}Y_i}=\sum_{i\in A}\bar Y_i$ for every $A\subset I$ and \textup{(ii)} the lattice generated by the $\bar Y_i$ is distributive.  Then $\overline{\bigcap_{i\in I}Y_i}=\bigcap_{i\in I}\bar Y_i$.
\end{lemma}

\begin{proof}
Induct on $|I|$; $|I|\le1$ is trivial.  Fix $l\in I$ and put $Y_i'=Y_i\cap Y_l\subset Y_l$ ($i\ne l$), with the filtration induced on $Y_l$ (the graded space of a subspace of $Y_l$ is the same computed in $Y_l$ or in $Q$).  For a pair, (i) gives $\dim(\bar Y_i+\bar Y_l)=\dim(Y_i+Y_l)$, so $\dim(\bar Y_i\cap\bar Y_l)=\dim(Y_i\cap Y_l)=\dim\overline{Y_i\cap Y_l}$, whence $\overline{Y_i\cap Y_l}=\bar Y_i\cap\bar Y_l$.  For $A\subset I\setminus\{l\}$,
\[
 \sum_A\bar Y_i'=\sum_A(\bar Y_i\cap\bar Y_l)\subset\overline{\sum_AY_i'}\subset\overline{\bigl(\sum_AY_i\bigr)\cap Y_l}\subset\overline{\sum_AY_i}\cap\bar Y_l=\Bigl(\sum_A\bar Y_i\Bigr)\cap\bar Y_l=\sum_A(\bar Y_i\cap\bar Y_l),
\]
by (i) and then the distributivity (ii).  So the family $(Y_i')$ in $Y_l$ satisfies (i); it satisfies (ii) because the $\bar Y_i'=\bar Y_i\cap\bar Y_l$ lie in the same distributive lattice.  By induction $\overline{\bigcap_{i\ne l}Y_i'}=\bigcap_{i\ne l}\bar Y_i'$, which is the claim.
\end{proof}

\subsection{The decomposition of a tight subspace}

\begin{proposition}\label{prop:pattern}
Let $W\subset E\otimes F$ be tight, $E=E_d$ the first letter.  Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Q$ has a basis $\mathfrak B$ such that every $Y_i$ is spanned by $\mathfrak B\cap Y_i$ and every $e\in\mathfrak B$ lies in exactly $u_\alpha\ge2$ of the subspaces $Y_i$, where $\alpha$ is its layer; the \emph{pattern} $P(e)=\{i:e\in Y_i\}$ has $|P(e)|\ge2$.
\item $h_Q$ is injective on $Q$, and $W=\{(v_i)\in\prod_iV_i:\sum_iv_i=0\}$.
\item Let $F_T=h_Q(\operatorname{span}\{e\in\mathfrak B:P(e)=T\})$ for $T\subset\{1,\dots,m\}$.  The $F_T$ are independent subspaces of $F$, $V_i=\bigoplus_{T\ni i}F_T$, $V_i\cap V_j=\bigoplus_{T\ni i,j}F_T$, and
\[
 W=\bigoplus_{T}A_T\otimes F_T=\sum_{i<j}(e_i-e_j)\otimes(V_i\cap V_j),\qquad B^\pi_i(W)=\bigoplus_{\substack{T\ni i\\ T\cap\{\pi_1,\dots,\pi_k\}\ne\varnothing}}F_T\ \ (i=\pi_{k+1}).
\]
\item For every ordering $\pi$ and every chart $\eta=T_{\omega'}$, the multiset of the numbers $\nu_y$ ($y\in Y$) of \Cref{lem:rank}, with zeros omitted, consists of $|T|-1$ repeated $\dim F_T$ times, for each $T$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Layers.}  Apply \Cref{lem:D} to each layer $V=Q_\alpha$, $Z_i=Z_{i\alpha}$, $a_i=1$, $\rho=u_\alpha$: (a) is \Cref{lem:HN}(i), (b) is $\sum_i\dim Z_{i\alpha}=u_\alpha b_\alpha$ together with the definition of $\psi$, and (c) holds because $\psi(\bar Y_i)=\sum_\alpha\psi_\alpha(Z_{i\alpha})=0$ with every $\psi_\alpha\ge0$ (\Cref{lem:loss}(b)).  So each $Q_\alpha$ has a basis adapted to all $Z_{i\alpha}$, and each of its vectors lies in exactly $u_\alpha$ of them; in particular $u_\alpha$ is an integer.  The lattice generated by the $\bar Y_i$ embeds, by the blockwise description of sums and intersections, in the product over $\alpha$ of the lattices generated by the $Z_{i\alpha}$, which are distributive.  By \Cref{lem:loss}(a) the hypotheses of \Cref{lem:Dprime} hold for $(Y_i)$.

\emph{Lifting.}  Let $\bar e$ be a vector of the adapted basis of $\Gr Q$, in the layer $\alpha$, of pattern $R$.  By \Cref{lem:Dprime}, $\bar e\in\bigcap_{i\in R}\bar Y_i=\overline{\bigcap_{i\in R}Y_i}$, so $\bar e$ is the class of some $e\in\bigcap_{i\in R}Y_i\cap H_\alpha$.  The lifts form a basis $\mathfrak B$ of $Q$; $e\in Y_i$ implies $\bar e\in\bar Y_i$, so the lifts lying in $Y_i$ are those with $i\in R$; there are $\dim\bar Y_i=\dim Y_i$ of them, and they are independent, so they span $Y_i$.  This proves the first part of (a), except for $u_\alpha\ge2$.

\emph{No singleton patterns.}  If $u_\alpha=1$, every vector of the layer has a one-element pattern, so $Z_{i\alpha}\cap\sum_{l\ne i}Z_{l\alpha}=0$ for all $i$.  By \Cref{lem:relspace}(b) and \Cref{lem:loss}(a), $\bar Y_i\subset\sum_{l\ne i}\bar Y_l$, so $Z_{i\alpha}=0$ for all $i$, contradicting \Cref{lem:HN}(ii).  So $u_\alpha\ge2$.

\emph{Injectivity.}  By \Cref{lem:tightstep}(b) equality holds in \Cref{lem:rank} for $\eta=T_{\omega'}$ and every $\pi$.  There the vector $\nu$ majorizes the vector $v$ ($u_\alpha-1$ repeated $b_\alpha$ times, entries integers in $[1,d]$), and $\sum p_{\nu_y}=\sum_\alpha b_\alpha p_{u_\alpha-1}$ because $P_d(u_\alpha-1)=p_{u_\alpha-1}$.  By \Cref{lem:karamata}(c), $\nu$ is a rearrangement of $v$ (padded by zeros).  Hence $\nu$ has exactly $b$ nonzero entries.  Since all $T_i$ lie in $\eta(h_Q(Q))$, which has $\dim h_Q(Q)$ elements, $\dim h_Q(Q)\ge b$, so $h_Q$ is injective.  The multiset of $\nu$ is as in (d): every vector of the layer $\alpha$ has a pattern of size $u_\alpha$, and the patterns of different layers have different sizes.  This proves (d).

\emph{(b), (c).}  As $h_Q$ is injective, $\ker(D\to F)=\ker(D\to Q)=W$, which is the first formula.  The $F_T$ are independent and $V_i=h_Q(Y_i)=\bigoplus_{T\ni i}F_T$ since $\mathfrak B$ is a basis adapted to $Y_i$; intersections of such sums are sums over the intersection of the index sets.  Write $v_i=\sum_{T\ni i}v_{i,T}$; then $\sum_iv_i=0$ iff $\sum_{i\in T}v_{i,T}=0$ for every $T$, which gives $W=\bigoplus_TA_T\otimes F_T$ (note $|T|\ge2$).  Each $A_T\otimes F_T$ is spanned by the vectors $(e_i-e_j)\otimes y$ with $i,j\in T$ and $y\in F_T\subset V_i\cap V_j$, and conversely, for $y\in V_i\cap V_j$, $(e_i-e_j)\otimes y\in W$ by the first formula; this gives the second expression.  Finally $X_k=\bigoplus_{T\cap\{\pi_1,\dots,\pi_k\}\ne\varnothing}\operatorname{span}\{e:P(e)=T\}$ (coordinate subspaces of $\mathfrak B$), so $B_i^\pi=g_i^{-1}(X_k)=h_Q(Y_i\cap X_k)$ is the stated sum.
\end{proof}

\subsection{The shape of tight subspaces}
Let $H_F\subset K^{\Pi_F^+}$ denote the tensor product of the zero-sum spaces of the letters of a word, where $\Pi^+_F=\prod_j\{1,\dots,d_j+1\}$.

\begin{theorem}\label{thm:shape}
Let $w=(E_{d_1},\dots,E_{d_n})$, $K$ a number field and $W\subset E_1\otimes\cdots\otimes E_n$ a tight $K$-subspace (in particular, a minimizer).  Then $W=H\cap K^S$ for $S=\supp W$, so $W$ is defined over $\Q$, and $W$ is spanned by products $(e_{a_1}-e_{b_1})\otimes\cdots\otimes(e_{a_n}-e_{b_n})$ of root differences.  If $W$ is a minimizer, then for every $j$, $W=\bigoplus_TA_T\otimes F_T$ as in \Cref{prop:pattern}, taking the $j$-th letter as the first letter.
\end{theorem}

\begin{proof}
We induct on $n$.  For $n=0$ the space $W$ is $0$ or $K$, $H=K$, and both assertions hold (the empty product is $1$).  Let $n\ge1$, $W\subset E\otimes F$ tight with $E=E_{d_1}$, and let $V_i=x_iW$.

\emph{Tightness of the slices.}  By \Cref{lem:tightstep}(a), $B_i^\pi(W)$ is tight for $w'$ for every $\pi$ and $i$.  Taking $i$ last, $V_i=B_i^\pi$ (\Cref{lem:B}(d)) is tight.  Taking $\pi=(j,i,\dots)$, $V_i\cap V_j=B_i^\pi$ (\Cref{lem:B}(d), using injectivity of $h_Q$, \Cref{prop:pattern}(b)) is tight.  (The two assertions are the two sentences that say that $V_i\cap V_j$ is the output slice of the prefix $(j)$ and that every output slice of every prefix is tight.)

\emph{Shortening.}  By induction, $V_i=H_F\cap K^{S_i}$, $S_i=\supp V_i$.  By \Cref{prop:pattern}(b), $z=(z_i)\in H=E\otimes H_F$ lies in $W$ iff $z_i\in V_i$ for all $i$, i.e.\ iff $z$ is supported on $\bigcup_i\{i\}\times S_i=\supp W$.  So $W=H\cap K^{\supp W}$.  The subspace $H\cap K^S$ is defined over $\Q$.

\emph{Root differences.}  By \Cref{prop:pattern}(c), $W=\sum_{i<j}(e_i-e_j)\otimes(V_i\cap V_j)$, and $V_i\cap V_j$ is spanned by products of root differences by induction.

The last assertion is \Cref{prop:pattern}(c) applied after permuting the letters; it is stated for minimizers because a minimizer is tight for every ordering of the letters, whereas tightness for the given ordering alone need not persist after permuting.
\end{proof}

\section{Product flags and clashes}
\label{sec:flags}

In this section the word is $E^{\otimes n}$ with $E=E_d$, $d\ge2$, $n\ge1$, $\Pi=\{1,\dots,d\}^n$, $p=p^{(d)}$, and $B(T)=\sum_{\ell}p_{|T\cap\ell|}$ over all $nd^{n-1}$ lines.  The set $\Pi$ is acted on by permutations of the coordinates, which preserve $B$.

\subsection{Flags, clashes}
For orderings $\sigma_1,\dots,\sigma_n$ of $\{1,\dots,d+1\}$ and $f^{(j)}_t=e_{\sigma_j(t+1)}-e_{\sigma_j(1)}$ these are flag bases (\Cref{def:flagbasis}); put $f_u=\bigotimes_jf^{(j)}_{u_j}$.  For a down-set $D\subset\Pi$ let $W_D=\operatorname{span}\{f_u:u\in D\}$.  By \Cref{lem:flagprice}, $\Delta(W_D)=B(D)$, so $W_D$ is a minimizer as soon as $B(D)=\beta(|D|)$.

For $T\subset\Pi$ and a direction $j$, the \emph{slices} are the sets
\[
 T_k=\bigl\{z\in\{1,\dots,d\}^{n-1}:(z_1,\dots,z_{j-1},k,z_j,\dots,z_{n-1})\in T\bigr\},\qquad 1\le k\le d,
\]
and the \emph{fibres} are the sets $J_z=\{k:z\in T_k\}$.  If $M$ is the $0/1$ matrix with $M(k,z)=1$ iff $(k,z)\in T$, the slices are the rows and the fibres the columns of $M$; the rows form a chain under inclusion if and only if the columns do.  Indeed, if two slices
$T_k,T_{k'}$ are not comparable, choose $z\in T_k\setminus T_{k'}$ and $z'\in T_{k'}\setminus T_k$;
then $k\in J_z\setminus J_{z'}$ and $k'\in J_{z'}\setminus J_z$, so the fibres $J_z,J_{z'}$ are not
comparable.  Conversely, if $J_z,J_{z'}$ are not comparable, choose $k\in J_z\setminus J_{z'}$ and
$k'\in J_{z'}\setminus J_z$; then $z\in T_k\setminus T_{k'}$ and $z'\in T_{k'}\setminus T_k$, so
$T_k,T_{k'}$ are not comparable.  We say $T$ has a \emph{clash in the direction $j$} if two slices are not comparable under inclusion (equivalently, two fibres are not).  A clash in the direction $j$ becomes a clash in the direction $1$ after permuting the coordinates, which preserves $|T|$ and $B(T)$.  Recall that $(d,n,r)$ is \emph{clash-free} if no $T$ with $|T|=r$ and $B(T)=\beta(r)$ has a clash in any direction.

\subsection{Sorting preserves clashes}
Let $q$ be a strictly concave sequence on $\{0,\dots,d\}$ and use $B_q(T)=\sum_\ell q_{|T\cap\ell|}$ and $\beta_q$ in place of $B$ and $\beta$.

\begin{lemma}[sorting]\label{lem:sort}
Let $T\subset\Pi$ satisfy $B_q(T)=\beta_q(|T|)$ and have a clash in the direction $1$.  Then there is $T^\ast\subset\Pi$ with $|T^\ast|=|T|$, $B_q(T^\ast)=\beta_q(|T|)$, with a clash in the direction $1$, such that $T^\ast$ meets every line in a direction $p\ge2$ in an initial segment; in particular all the slices of $T^\ast$ in the direction $1$ are down-sets.
\end{lemma}

\begin{proof}
Let $p\ge2$ and let $T'=\kappa_p(T)$ be the compression in the direction $p$.  By the proof of \Cref{lem:compress}, in every plane $P$ spanned by the directions $p$ and $q'\ne p$, the multiset of counts on the lines in the direction $q'$ is replaced by one that majorizes it, so by \Cref{lem:karamata}(c) $B_q$ does not increase, and it decreases strictly unless the multiset is unchanged.  Since $T$ is a minimizer, $T'$ is also a minimizer and the multiset is unchanged in every plane.  Take $q'=1$: the plane through a line $\lambda$ in the direction $p$ of the slice space has the $0/1$ matrix whose columns are the sets $T_k\cap\lambda$, $1\le k\le d$ ($k$ the coordinate $1$).  By \Cref{lem:karamata}(b), equality of the multisets means that for every such $\lambda$, the sets $T_k\cap\lambda$ ($k=1,\dots,d$) form a chain.  Hence for all $k,k'$
\[
 |T_k\cap T_{k'}|=\sum_\lambda|T_k\cap\lambda\cap T_{k'}|=\sum_\lambda\min(|T_k\cap\lambda|,|T_{k'}\cap\lambda|)=|T'_k\cap T'_{k'}|,
\]
because the compressed sets $T'_k\cap\lambda$ are initial segments of $\lambda$.  Also $|T'_k|=|T_k|$.  Two sets are comparable iff $|T_k\cap T_{k'}|=\min(|T_k|,|T_{k'}|)$, so the clash survives.  The sum $\sum_{u\in T}\sum_{p\ge2}u_p$ decreases strictly under every compression that changes the set; iterating over $p=2,\dots,n$ ends at $T^\ast$ fixed by $\kappa_2,\dots,\kappa_n$.
\end{proof}

\subsection{The equivalence}

\begin{theorem}\label{thm:flags}
Let $d\ge2$, $n\ge1$ and $0\le r\le d^n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $(d,n,r)$ is clash-free, then every $r$-dimensional subspace $W$ of $E^{\otimes n}\otimes\Qbar$ with $\Delta(W)=\beta(r)$ equals $W_D$ for some orderings $\sigma_j$ and some down-set $D$ with $|D|=r$ and $B(D)=\beta(r)$.  Conversely every such $W_D$ attains $\beta(r)$.
\item If $(d,n,r)$ is not clash-free, there is an $r$-dimensional subspace $W$ of $E^{\otimes n}$, defined over $\Q$, with $\Delta(W)=\beta(r)$, which is not of the form $W_D$ for any orderings $\sigma_j$ and any down-set $D$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \textup{(a)}]
The converse was noted above.  Let $W$ be a minimizer defined over a number field $K$; it is tight, and by \Cref{prop:pattern} it has, for each direction, the decomposition $W=\bigoplus_TA_T\otimes F_T$; after permuting the factors we take the direction $j=1$ and write $\mathcal T=\{T:F_T\ne0\}$.  Let $m=d+1$.

\emph{Step 1: $\mathcal T$ is a chain.}  Suppose $T,T'\in\mathcal T$ are not comparable; choose $i\in T\setminus T'$ and $i'\in T'\setminus T$, and let $\pi$ be an ordering with $\{i,i'\}$ as its last two entries.  Since $|T|\ge2$, $T\setminus\{i\}$ is a nonempty subset of $\{1,\dots,m\}\setminus\{i,i'\}$, hence of the first $m-2$ entries; so $F_T\subset B_i^\pi$ by \Cref{prop:pattern}(c).  Likewise $F_{T'}\subset B_{i'}^\pi$.  As $i'\notin T$ and the $F_{T''}$ are independent, $F_T\cap B_{i'}^\pi=0$, and likewise $F_{T'}\cap B_i^\pi=0$.  Thus $B_i^\pi$ and $B_{i'}^\pi$ are not comparable.

Let $\eta=T_{\omega'}$ be one of the charts and $T_k^\eta=\eta(B^\pi_{\pi_{k+1}})$ the slices of $T^{\rm out}=T_{(\pi,\omega')}(W)$.  By \Cref{prop:pattern}(d),
$\sum_y\binom{\nu_y}2=\sum_T\dim F_T\binom{|T|-1}2$.  On the other hand, by \Cref{prop:pattern}(c), for $i$ preceding $i'$ in $\pi$, $B_i\cap B_{i'}=\bigoplus F_T$ over the $T\ni i,i'$ with $T\cap\{\text{entries before }i\}\ne\varnothing$, i.e.\ with $i$ not the first element of $T$ in the order $\pi$; for a given $T$ there are $\binom{|T|-1}2$ such pairs.  So $\sum_{\{i,i'\}}\dim(B_i\cap B_{i'})=\sum_T\dim F_T\binom{|T|-1}2$ too.  By monotonicity of the chart, $|\eta(B_i)\cap\eta(B_{i'})|\ge|\eta(B_i\cap B_{i'})|=\dim(B_i\cap B_{i'})$ for each pair, and $\sum_y\binom{\nu_y}2=\sum_{\{i,i'\}}|\eta(B_i)\cap\eta(B_{i'})|$; so equality holds for each pair.  If $\eta(B_i)\subset\eta(B_{i'})$ then $\dim(B_i\cap B_{i'})=|\eta(B_i)|=\dim B_i$ and $B_i\subset B_{i'}$, a contradiction; the same for the other inclusion.  So the slices $\eta(B_i),\eta(B_{i'})$ of $T^{\rm out}$ are not comparable: $T^{\rm out}$ has a clash in the direction $1$.  But $|T^{\rm out}|=r$ and $B(T^{\rm out})=\beta(r)$, contradicting the hypothesis.

\emph{Step 2: a flag presentation in the direction $1$.}  Let $T_1\subsetneq\cdots\subsetneq T_l$ be the elements of $\mathcal T$.  Choose an ordering $\sigma$ of $\{1,\dots,m\}$ with $T_s=\{\sigma(1),\dots,\sigma(|T_s|)\}$, and let $f_t=e_{\sigma(t+1)}-e_{\sigma(1)}$.  Then $A_{T_s}$ has the basis $f_1,\dots,f_{|T_s|-1}$ and
\[
 W=\bigoplus_sA_{T_s}\otimes F_{T_s}=\bigoplus_{t=1}^{d}f_t\otimes G_t,\qquad G_t=\bigoplus_{s:\,|T_s|\ge t+1}F_{T_s},\quad G_1\supset G_2\supset\cdots\supset G_d .
\]

\emph{Step 3: all directions.}  Doing this for each direction $j$ (with the $j$-th factor moved to the front) gives orderings $\sigma_j$, flag bases $(f^{(j)}_t)_t$ and decreasing families of subspaces $G_t^{(j)}$ of the product of the other factors with $W=\bigoplus_tf^{(j)}_t\otimes G^{(j)}_t$.  Let $\epsilon^{(j)}_t$ be the idempotent of $E$ with image $Kf^{(j)}_t$ and kernel the span of the other $f^{(j)}_s$, and $N^{(j)}_{t,s}$ ($s<t$) the endomorphism sending $f^{(j)}_t$ to $f^{(j)}_s$ and the other $f^{(j)}_{t'}$ to $0$; denote also by $\epsilon^{(j)}_t$, $N^{(j)}_{t,s}$ the operators acting in the $j$-th factor of $E^{\otimes n}$.  The presentation shows that $W$ is invariant under all of them: $\epsilon_t^{(j)}(f_s\otimes y)=\delta_{st}f_s\otimes y$, and $N_{t,s}^{(j)}(f_t\otimes y)=f_s\otimes y$ with $y\in G_t\subset G_s$.  The operators $\epsilon_u=\prod_j\epsilon^{(j)}_{u_j}$, $u\in\Pi$, are commuting idempotents (acting on different tensor factors), with $\sum_u\epsilon_u=\mathrm{id}$ and $\operatorname{im}\epsilon_u=Kf_u$.  So $W=\bigoplus_u\epsilon_uW=\operatorname{span}\{f_u:u\in D\}$ for $D=\{u:f_u\in W\}$, and $D$ is a down-set because $N^{(j)}_{u_j,s}f_u=f_{u'}$ for $u'$ obtained by replacing $u_j$ by $s<u_j$.  So $W=W_D$, $|D|=r$ and $B(D)=\Delta(W)=\beta(r)$.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Let $T$ be a minimizer with a clash; after permuting coordinates the clash is in the direction $1$, and by \Cref{lem:sort} (applicable because $p$ is strictly concave) we may assume that $T$ meets every line in a direction $p\ge2$ in an initial segment.  Let $\Pi'=\{1,\dots,d\}^{n-1}$, $J_y=\{k:(k,y)\in T\}$ for $y\in\Pi'$.  The slices being down-sets, $y\le y'$ implies $J_y\supset J_{y'}$.  For $J\ne\varnothing$ let $I(J)=\{1\}\cup\{k+1:k\in J\}$ and $U(J)=A_{I(J)}\subset E_\Q$ (so $\dim U(J)=|J|$), and $U(\varnothing)=0$; then $J\subset J'$ implies $U(J)\subset U(J')$, and for nonempty $J,J'$ with $J\not\subset J'$ we have $U(J)\not\subset U(J')$.  Put $U_y=U(J_y)$, let $(f_y)_{y\in\Pi'}$ be the product basis of $F=E^{\otimes(n-1)}$ for the orderings $\sigma_j=\mathrm{id}$, and
\[
 W=\sum_{y\in\Pi'}U_y\otimes\Q f_y\ \subset E\otimes F,\qquad\dim W=\sum_y|J_y|=|T|=r .
\]
\emph{$\Delta(W)=B(T)$.}  The lattice of $W$ is $\bigoplus_y(L\cap U_y)\otimes\Z f_y$.  Let $f^\perp_y=\bigotimes_{j\ge2}f^{(j)\perp}_{y_j}$ be the Gram--Schmidt vectors; $f_y=f_y^\perp+\sum_{y'<y}c_{y,y'}f^\perp_{y'}$.  For $u\in U_y$ and $y'<y$ we have $u\in U_{y'}$.  So the change from the basis $\{\varepsilon_{y,s}\otimes f_y\}$ to $\{\varepsilon_{y,s}\otimes f^\perp_y\}$ ($\varepsilon_{y,s}$ a $\Z$-basis of $L\cap U_y$) is block-triangular with identity diagonal blocks, hence has determinant one, and the second family is orthogonal between different $y$.  Therefore
\[
 \Delta(W)=\sum_y\bigl(\Delta(U_y)+|J_y|\log\|f_y^\perp\|\bigr)=\sum_yp_{|J_y|}+\sum_{(k,y)\in T}\sum_{j\ge2}\delta_{y_j},\qquad \delta_t=p_t-p_{t-1},
\]
by \Cref{lem:support} and the computation of \Cref{lem:flagprice}.  The first sum is the cost of the lines in the direction $1$.  Since $T$ meets each line in a direction $j\ge2$ in an initial segment $\{1,\dots,k\}$ and $\sum_{t\le k}\delta_t=p_k$, the second sum is the cost of the lines in the directions $j\ge2$.  So $\Delta(W)=B(T)=\beta(r)$.

\emph{$W$ is not a product-flag down-set span.}  Suppose $W=\operatorname{span}\{f'_u:u\in D'\}$ for orderings $\sigma'_j$ and a down-set $D'$.  For a nonzero linear form $\varphi$ on $F$, let $c_\varphi=\mathrm{id}\otimes\varphi\colon E\otimes F\to E$.  In terms of the basis $f'_{(t,y)}=f'^{(1)}_t\otimes f'_y$, $c_\varphi(W)$ is spanned by the $f'^{(1)}_t$ for which some $y$ with $\varphi(f'_y)\ne0$ has $(t,y)\in D'$; since $D'$ is a down-set, this set of $t$ is an initial segment.  So the subspaces $c_\varphi(W)$ are all members of one flag $\{0\}\cup\{\operatorname{span}(f'^{(1)}_1,\dots,f'^{(1)}_t)\}$ and are totally ordered by inclusion.  But with $\varphi_y$ the coordinate form of $f_y$ we have $c_{\varphi_y}(W)=U_y$.  Since $T$ has a clash in the direction $1$, there are $y,y'$ with $J_y,J_{y'}$ not comparable, hence $U_y,U_{y'}$ not comparable.  This is a contradiction.
\end{proof}

\subsection{Reduction to bands}
Let $q$ be strictly concave with $q_0=0$, put $\delta_t=q_t-q_{t-1}$ ($1\le t\le d$), which is strictly decreasing, and write $C=B_q$.  For $z\in\{1,\dots,d\}^{m}$ let $w_m(z)=\sum_{j}\delta_{z_j}$.  For a down-set $S\subset\{1,\dots,d\}^m$ every line meets $S$ in an initial segment, so $C_m(S)=\sum_{u\in S}w_m(u)$ (as in the proof of \Cref{lem:flagprice}; compare \cite[Part~I, Lemma~3]{AhlswedeCai}).

Let $T\subset\Pi$ have all direction-$1$ slices $S_1,\dots,S_d$ down-sets, and put $\nu(z)=\#\{k:z\in S_k\}$ for $z\in\Pi'=\{1,\dots,d\}^{n-1}$; $\nu$ is antitone.  The lines in the direction $1$ are indexed by $z$, with $|T\cap\ell_z|=\nu(z)$, and the other lines lie in the slices.  So
\begin{equation}
 C(T)=\sum_kC_{n-1}(S_k)+\sum_zq_{\nu(z)}=\sum_{z\in\Pi'}\bigl[\nu(z)w_{n-1}(z)+q_{\nu(z)}\bigr]=:F(\nu),
 \label{eq:profile}
\end{equation}
which depends only on $\nu$.  The set $D(\nu)=\{(k,z):k\le\nu(z)\}$ is a down-set with slices $L_k=\{z:\nu(z)\ge k\}$ (a chain), the same profile and, by~\eqref{eq:profile}, the same cost.

For $1\le i<i'\le d$ the \emph{band} of $\nu$ is $L_i\setminus L_{i'}=\{z:i\le\nu(z)<i'\}$.  A set of points of $\Pi'$ is \emph{connected} if its comparability graph (with the coordinatewise order) is connected; the empty set is connected.

\begin{proposition}\label{prop:bands}
Let $q$ be strictly concave, $q_0=0$.  $(d,n,r)$ is clash-free for $q$ \textup(no minimizer of $B_q$ of size $r$ has a clash in any direction\textup) if and only if, for every down-set $D\subset\Pi$ with $|D|=r$ and $B_q(D)=\beta_q(r)$, every direction $j$ and every $1\le i<i'\le d$, the band $\{i\le\nu_j<i'\}$ of the profile $\nu_j$ of $D$ in the direction $j$ is connected.
\end{proposition}

\begin{proof}
We use the direction $1$ throughout (the others are obtained by permuting coordinates).  Let $\nu$ be an antitone function $\Pi'\to\{0,\dots,d\}$; we call a decomposition $\nu=\sum_k\mathbf 1_{S_k}$ into $d$ down-sets of $\Pi'$ a \emph{chain decomposition} if its members are pairwise comparable under inclusion (in any order).  Up to the order of the members such a decomposition is unique, with the members the nested sets $L_1\supset\cdots\supset L_d$; the cost $F(\nu)$ does not depend on the order of the slices.

\emph{Claim:} $\nu$ has a decomposition that is not a chain decomposition iff some band of $\nu$ is not connected.  ($\Leftarrow$) Let $L_i\setminus L_{i'}=A\sqcup B$ with $A,B\ne\varnothing$ and no element of $A$ comparable with an element of $B$.  The sets $L_{i'}\cup A$ and $L_{i'}\cup B$ are down-sets: if $z\le a\in A$ then $z\in L_i=L_{i'}\sqcup A\sqcup B$, and $z\notin B$ because $z$ and $a$ are comparable.  They are not comparable, and replacing $L_i,L_{i'}$ by them does not change $\sum_k\mathbf 1_{S_k}$.  ($\Rightarrow$) Given a non-chain decomposition, replace an incomparable pair $(S,S')$ by $(S\cup S',S\cap S')$; this keeps the down-sets and $\nu$, and strictly increases $\sum_k|S_k|^2$.  The process ends at the chain decomposition.  At the last step, the two new members are $L_i\supsetneq L_{i'}$ with $i<i'$, $S\cup S'=L_i$, $S\cap S'=L_{i'}$, and $A=S\setminus S'$, $B=S'\setminus S$ are nonempty with $A\sqcup B=L_i\setminus L_{i'}$.  If $b\in B$ were comparable with $a\in A$, say $b\le a$, then $b\in S$ (down-set), so $b\in S\cap S'=L_{i'}$, a contradiction; similarly if $a\le b$.

Now suppose $T$ is a minimizer with a clash in the direction $1$.  By \Cref{lem:sort} we may assume that its slices are down-sets; its profile $\nu$ has, by the first part of the proof, a non-chain decomposition, and the chain decomposition gives $D(\nu)$, a down-set with $|D(\nu)|=r$ and $B_q(D(\nu))=F(\nu)=\beta_q(r)$, whose profile in the direction $1$ is $\nu$ and has a disconnected band.  Conversely, if a minimizing down-set $D$ has a profile $\nu$ in the direction $1$ with a disconnected band, the non-chain decomposition has down-set slices, the profile $\nu$, and cost $F(\nu)=B_q(D)=\beta_q(r)$ by~\eqref{eq:profile}; it is a minimizer with a clash.
\end{proof}

\subsection{The cases that are clash-free}
\label{sec:clash}

\begin{theorem}\label{thm:clashfree}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $n\le2$, $(d,n,r)$ is clash-free for all $d\ge2$ and all $r$, and for every strictly concave $q$.
\item If $d=2$, $(2,n,r)$ is clash-free for all $n\ge1$ and all $r$, and for every strictly concave $q$.
\item $(d,n,r)$ is clash-free for all $r$ when $(d,n)=(3,3)$, $(4,3)$ and $(3,4)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \textup{(a)}]
For $n=1$ the slices are subsets of a point, hence comparable.  For $n=2$, by \Cref{lem:sort} a minimizer with a clash yields a minimizer with a clash whose slices are down-sets of $\{1,\dots,d\}$, that is, initial segments, which form a chain.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
Let $d=2$ and $q$ strictly concave, $q_0=0$.  Then $q_t=\tfrac12q_2t+c\,\mathbf 1[t=1]$ with $c=q_1-\tfrac12q_2>0$, so $B_q(T)=\tfrac12q_2\,n|T|+c|\partial T|$, where $\partial T$ is the set of edges of the cube $\{1,2\}^n$ (the lines) with exactly one endpoint in $T$.  Suppose $T$ is a minimizer of size $r$ with a clash in the direction $1$, with slices $S_1,S_2\subset\{1,2\}^{n-1}$ of sizes $s_1,s_2$.  Then $|\partial T|=|\partial S_1|+|\partial S_2|+|S_1\triangle S_2|$, and $|S_1\triangle S_2|=s_1+s_2-2|S_1\cap S_2|>|s_1-s_2|$ because $S_1,S_2$ are not comparable.  By the edge-isoperimetric theorem of Harper, Lindsey, Bernstein and Hart~\cite{Harper,Lindsey,Bernstein,Hart} (stated for the binary order in~\cite[\S1]{Ellis}, and, for the lexicographic order, which differs from it by an automorphism of the cube, in~\cite[Theorem~1.3]{EKL}) the initial segments $I_{s_1}\subset I_{s_2}$ (or $I_{s_2}\subset I_{s_1}$) of the binary order, which are nested, satisfy $|\partial I_s|=\min_{|S|=s}|\partial S|$.  The set $T^\ast$ with slices $I_{s_1},I_{s_2}$ has $|T^\ast|=r$ and $|\partial T^\ast|=|\partial I_{s_1}|+|\partial I_{s_2}|+|s_1-s_2|<|\partial T|$, contradicting minimality.  For $d=2$, (b) also follows from the equality clause of \cite[Theorem~3.6]{BakerHL} and \Cref{thm:flags}(b), since for $d=2$ every strictly concave $q$ has the same minimizers as the edge boundary.  Indeed, write $e'_0,e'_1$ for the basis of $\Z^2$ called $e_0,e_1$ in \cite[\S3.1]{BakerHL}.  The map $e'_0\mapsto e_2-e_1$, $e'_1\mapsto e_3-e_1$ is an isometry from the hexagonal lattice of \cite{BakerHL} onto $E_2$; it carries the three lines $Ke'_0$, $Ke'_1$ and $K(e'_1-e'_0)$ of \cite[\S3.1]{BakerHL} to $K(e_2-e_1)$, $K(e_3-e_1)$ and $K(e_3-e_2)$, which are the lines $Kf_1$ spanned by the first vectors of the flag bases of $E_2$.  For a down-set $D$ and bases $(b_1,b_2)$ of the factors, the span of the products $b_u$, $u\in D$, depends only on the lines $Kb_1$.  So the spaces $W_D$ of \cite[Theorem~3.6]{BakerHL} are the product-flag down-set spans of $E_2^{\otimes n}$.
\end{proof}

For (c) we use \Cref{prop:bands}: it suffices to find, for every $r$, all minimizing down-sets of size $r$ and to check that all bands of all their profiles are connected.  This is a finite computation, which we carry out for the ordinary prices $p=p^{(d)}$.  At a fixed size $r$ every point lies on $n$ lines, so $\sum_\ell|T\cap\ell|=nr$, and
\[
 2B(T)=\log K(T)-\frac{nr}d\log(d+1),\qquad K(T)=\prod_\ell\bigl(|T\cap\ell|+1\bigr)\in\Z .
\]
So minimizing $B$ over subsets of a given size is minimizing the integer $K$; all comparisons below are comparisons of integers.

\begin{proof}[Proof of \textup{(c)}]
\emph{First method: exhaustive enumeration.}  We list all down-sets of $\{1,\dots,d\}^n$.  Their numbers are $980$ for $(3,3)$, $232{,}848$ for $(4,3)$ and $17{,}792{,}748$ for $(3,4)$; for $n=3$ these are the numbers of plane partitions in a $d\times d\times d$ box, given by MacMahon's formula~\cite[Theorem~1]{Krattenthaler} at $q=1$, and for $(3,4)$ the number was confirmed by an independent count by a row-transfer method.  For each down-set $D$ we compute $K(D)$ exactly, record for each $r$ the minimum of $K$, and, for every minimizer, the profile in each direction and the bands for all $1\le i<i'\le d$, testing whether each band is connected.  The enumeration covers all down-sets; by \Cref{lem:compress}, $\beta(r)$ is the minimum over them.  The outcome: for $(3,3)$ there are $28$ sizes $r=0,\dots,27$ and $110$ minimizing down-sets; for $(4,3)$, $65$ sizes and $312$ minimizing down-sets; for $(3,4)$, $82$ sizes and $1175$ minimizing down-sets.  In every case, in every direction, every band of every profile is connected.

\emph{Second method: dynamic programming over the slice chain.}  For a down-set $D$ with slice chain $L_1\supset\cdots\supset L_d$ in the direction $1$, $K(D)=\prod_kK_{n-1}(L_k)\cdot\prod_k\bigl(\tfrac{k+1}k\bigr)^{|L_k|}$, where $K_{n-1}$ is the corresponding integer for $\{1,\dots,d\}^{n-1}$, since a line in the direction $1$ meeting $D$ in $j$ points contributes $j+1=\prod_{k\le j}\frac{k+1}k$.  Using this, one computes by dynamic programming over the lists of down-sets of $\{1,\dots,d\}^{n-1}$ the minimum of $\log K$ over chains of a given size, in floating-point arithmetic with a tolerance of $10^{-6}$; all chains within the tolerance are re-evaluated with exact integers $K$, and the exact minimizers are tested for connected bands.  This method does not enumerate the down-sets of $\{1,\dots,d\}^n$; it reproduces the counts of minimizers $110$, $312$ and $1175$ found by the first method, and again finds that all bands are connected.  The two methods agree. The second method is a cross-check; the first method is exact and exhaustive and carries the proof.  The programs for both methods are deposited with this version, with instructions and their outputs.

By \Cref{prop:bands}, $(d,n,r)$ is clash-free for all $r$ in the three cases.
\end{proof}

\begin{remark}\label{rem:evidence}
The second method also ran, at $n=3$, for $d=5,6,7$; it found $653$, $1162$ and $1908$ minimizing down-sets, all with connected bands.  We do not use these runs.  The band check was also run for twenty random strictly concave price sequences at $(d,n)=(3,3)$ and for fifteen at $(4,3)$ without finding a disconnected band.  An exhaustive search over all subsets of $\{1,\dots,3\}^3$, and over all subsets of $\{1,2\}^5$, finds no minimizer with a clash for the ordinary prices.  The programs for these runs are deposited with this version.  These are computations, not proofs.
\end{remark}

\begin{remark}[a sharp example]\label{rem:sharp}
For $d=3$ the sequence $q=(0,a,b,0)$ with $a,b>0$ is strictly concave exactly when $a<2b$ and $b<2a$.  For the cost $B_q$ on subsets of $\{1,2,3\}^3$, an exhaustive computation over all $2^{27}$ subsets with exact rational arithmetic (the programs are deposited with this version), over all ratios $a/b$ (at each size the set of minimizers is constant on each open interval between finitely many breakpoints), finds no minimizer with a clash when $\tfrac12<a/b<2$.  At the endpoints, minimizers with a clash exist: for $a/b=\tfrac12$ in sizes $2,4,6,7,12,13$, and for $a/b=2$ in sizes $14,15,20,21,23,25$.  For instance, in size $2$, two points not on a common line have cost $6a$, and two points on a common line have cost $4a+b$; they tie when $b=2a$, and the former pair has a clash.  The other endpoint follows by complementation.  For $T\subset\{1,2,3\}^3$ let $T^c$ be its
complement.  Every line has three points, so $|T^c\cap\ell|=3-|T\cap\ell|$ and
$B_q(T^c)=B_{\tilde q}(T)$ with $\tilde q_t=q_{3-t}$, that is, $\tilde q=(0,b,a,0)$, the sequence of
the same form with the ratio $b/a$ in place of $a/b$.  Since $T\mapsto T^c$ is a bijection from the
sets of size $r$ to the sets of size $27-r$, $T^c$ minimizes $B_q$ among sets of size $27-r$ if and
only if $T$ minimizes $B_{\tilde q}$ among sets of size $r$.  In every direction the slices of
$T^c$ are the complements in $\{1,2,3\}^2$ of the slices of $T$, and complementation reverses
inclusion, so $T^c$ has a clash if and only if $T$ has one.  As multiplying $q$ by a positive
constant does not change the minimizers, the sizes with a minimizer with a clash at $a/b=2$ are
the numbers $27-r$ for the sizes $r$ with one at $a/b=\tfrac12$; this is how the second list arises
from the first.  In particular, at $a/b=2$ the complement of a pair of points not on a common line
is a minimizer of size $25$ with a clash.  So the conclusion of clash-freeness fails at both
endpoints of the interval of strict concavity.
\end{remark}

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed and
approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}